\documentclass[11pt,oneside]{article}

\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black,
  pdftitle={Border-Rank Hasse Failures Across All Dimensions, All Orders, and Degree-Four Clebsch Quartics},
  pdfauthor={David Ganz}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\GG}{\mathbb{G}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Mat}{\mathrm{Mat}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Jac}{\mathrm{Jac}}
\newcommand{\Br}{\mathrm{Br}}
\newcommand{\Spec}{\mathrm{Spec}}
\newcommand{\Hilb}{\mathrm{Hilb}}
\newcommand{\VSP}{\mathrm{VSP}}
\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\Hess}{\mathrm{Hess}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\Sing}{\mathrm{Sing}}
\newcommand{\rk}{\mathrm{rank}}
\newcommand{\coker}{\mathrm{coker}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Span}{\mathrm{span}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Hom}{\mathrm{Hom}}

\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\disc}{\mathrm{disc}}
\newcommand{\divr}{\mathrm{div}}

\newcommand{\wrank}{\mathrm{wrank}}
\newcommand{\uwrank}{\underline{\mathrm{wrank}}}
\newcommand{\T}{\mathsf{T}}
\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{mcy}{"58}

\allowdisplaybreaks
\title{\Large\bfseries Border-Rank Hasse Failures Across All Dimensions,\\
All Orders, and Degree-Four Clebsch Quartics}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct rational tensors whose border rank over every completion of $\mathbb Q$ is smaller than their border rank over $\mathbb Q$. We use Laurent series over the ground field. For a ternary cubic with smooth Hessian curve, weighted Waring border rank four and tensor border rank four of its polarization are both equivalent to the existence of a rational point on that curve. We realize the cubic $F_1$ of Cremona, Fisher, O'Neil, Simon and Stoll, a torsor for the elliptic curve 681b1 (LMFDB 681.e2), as a Hessian. Adding independent cubes gives examples in every dimension $n\ge 3$ with local border rank $n+1$ and rational border rank $n+2$. The same gap occurs in concise tensors of order $d\ge 3$ with first three dimensions $n$ and remaining dimensions between $1$ and $n-2$. We also prove additivity for a shared linear block attached to a polarized ternary cubic with smooth Hessian. Finally, an explicit Clebsch ternary quartic has weighted Waring border rank five everywhere locally and at least six over $\mathbb Q$. Its apolar quintic pencil has locally split fibers with repeated roots and no rationally split fiber.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

A central question in arithmetic geometry and algebraic complexity theory is how the rank and algebraic border rank of a tensor or homogeneous form behave under field extension, and in particular whether they satisfy the \emph{Hasse (local--global) principle} over $\Q$: if a tensor $T \in \Q^{n_1} \otimes \cdots \otimes \Q^{n_d}$ has border rank at most $r$ over every completion $\Q_v$ ($v \le \infty$), must it have border rank at most $r$ over $\Q$?

Over $\C$, algebraic border rank is governed by secant varieties $\sigma_r$ and invariant-theoretic equations such as Strassen's degree-$9$ equation for $3 \times 3 \times 3$ tensors~\cite{Strassen83} and Clebsch's catalecticant determinant for ternary quartics~\cite{Clebsch1861,Landsberg12}. Over $\Q$, however, the arithmetic of the fibers of the Waring and tensor-rank sum maps introduces genuine Diophantine obstructions.
A degeneration in this paper is defined over the Laurent series field of the specified ground field. This distinction matters even over the real numbers. In the quartic example the real degeneration uses colliding points, whereas every squarefree fiber of its pencil has negative discriminant. For the cubic example the local decompositions can be taken exact.

For broader context on ranks over the reals see~\cite{BT15,Reznick92}. The two examples use different arithmetic tests. For the cubic we restrict a determinant to a moving hyperplane to obtain a point on a plane curve. For the quartic we specialize a product of five linear factors. Specialization preserves splitting over the residue field but may merge roots. This explains why the criterion for border rank must include the singular fibers.

\subsection{Conventions and Definitions}

Throughout this paper, let $K$ be a field.
\begin{itemize}
  \item For an order-$d$ tensor $T \in K^{n_1} \otimes \cdots \otimes K^{n_d}$ ($d \ge 3$), $\rk_K(T)$ denotes its \emph{tensor rank} over $K$, and $B_K(T)$ denotes its \emph{algebraic border rank} over $K$: the minimum integer $r \ge 0$ such that there exist $v_{i,k}(\varepsilon) \in K((\varepsilon))^{n_k}$ ($1 \le i \le r$, $1 \le k \le d$) satisfying
  \[
    \sum_{i=1}^r v_{i,1}(\varepsilon) \otimes \cdots \otimes v_{i,d}(\varepsilon) \in T + \varepsilon K[[\varepsilon]]^{n_1 \times \cdots \times n_d}.
  \]
  A tensor $T$ is \emph{concise} if every mode flattening $T_{(k)}\colon (K^{n_k})^\ast \to \bigotimes_{j \neq k} K^{n_j}$ is injective.
  \item For a homogeneous form $F \in K[x_1,\dots,x_n]_d$ with $\operatorname{char}(K) \nmid d!$, $\wrank_K(F) = \wrank_K^{\mathrm{wt}}(F)$ and $\uwrank_K(F) = \uwrank_K^{\mathrm{wt}}(F)$ denote its \emph{weighted Waring rank} and \emph{weighted Waring border rank} over $K$: the minimum $r$ such that $F = \sum_{i=1}^r c_i \ell_i^d$ ($c_i \in K$, $\ell_i \in K[x_1,\dots,x_n]_1$) or $\sum_{i=1}^r c_i(\varepsilon) \ell_i(\varepsilon)^d \in F + \varepsilon K[[\varepsilon]][x_1,\dots,x_n]_d$, respectively. (When we consider \emph{unweighted} decompositions $c_i = 1$, we write $\wrank_K^{\mathrm{unwt}}$ and $\uwrank_K^{\mathrm{unwt}}$.)
  \item For a cubic form $F \in K[x_1,\dots,x_n]_3$ ($\operatorname{char}(K) \neq 2, 3$), $T_F \in \Sym^3(K^n)$ denotes its polarized symmetric $n \times n \times n$ tensor, whose slice matrix is $M_F(x) = \frac{1}{6}\Hess(F)(x)$. Polarization gives $B_K(T_F) \le \uwrank_K(F) \le \wrank_K(F)$.
  \item A split polynomial is a product of linear factors over the field in question, up to a nonzero scalar. We count decompositions up to reordering and rescaling the linear forms with inverse adjustment of the weights.
\end{itemize}

\subsection{Main Results}

Theorems A and B concern smooth-Hessian cubics and the tensors constructed from them. Theorem C treats a block extension in which the third mode stays fixed. Theorems D and E distinguish split decompositions of quartics from Galois-stable configurations.

\begin{mainthm}[$3 \times 3 \times 3$ Rank-$4$ Theory and Explicit $7$-Term Integer Hasse Failure]
\label{thm:main-A}
Let $K$ be any infinite field of characteristic $\neq 2, 3$, and let $f \in K[x,y,z]_3$ be a ternary cubic with smooth Hessian cubic $H_f = V(\det\Hess(f)) \subset \PP^2_K$ and Jacobian $E = \Jac(H_f)$. When $H_f(K)$ is nonempty, choose an origin $O$, let $Q$ represent the nontrivial two-torsion bundle of the symmetric matrix $M_f$ (Lemma~\ref{lem:sym-2tors}), and let $\bar h$ be the image of $[\mathcal O_{H_f}(1)(-3O)]$ in $E(K)/\langle Q\rangle$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\uwrank_K(f) = 4 \iff B_K(T_f) = 4 \iff H_f(K) \neq \emptyset$, and $\uwrank_K(f) \le \wrank_K(f) \le 5$.
  \item $\wrank_K(f) = 4 \iff \rk_K(T_f) = 4 \iff H_f(K) \neq \emptyset$ and either $|E(K)| \ge 8$ or ($E(K) \cong \Z/6\Z$ and $\bar{h} = 0$ in $E(K)/\langle Q \rangle$).
  \item Over $\Q$, on inputs given by a ternary cubic $f$ with smooth Hessian, weighted Waring border rank at most four and tensor border rank at most four for its polarization reduce to each other in polynomial time. Each reduces to rational solubility of a smooth plane cubic.
  \item The explicit $7$-term single-digit integer ternary cubic
  \[
    f_{\Sha}(x,y,z) := 4x^3 - 3x^2 y - 6xy^2 - 3xz^2 + 8y^3 - 9y^2 z + 3yz^2 \in \Z[x,y,z]_3
  \]
  violates the Hasse principle for both Waring border rank and $3 \times 3 \times 3$ symmetric tensor border rank:
  \begin{align*}
    \uwrank_{\Q_v}(f_{\Sha}) &= B_{\Q_v}(T_{f_{\Sha}}) = 4 \quad (\forall\, v \le \infty), \\
    \uwrank_{\Q}(f_{\Sha}) &= \wrank_{\Q}(f_{\Sha}) = B_{\Q}(T_{f_{\Sha}}) = 5.
  \end{align*}
\end{enumerate}
\end{mainthm}

\begin{mainthm}[All-Dimension and All-Order Concise Border-Rank Hasse Towers]
\label{thm:main-B}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every integer $n \ge 3$, the explicit $(n+4)$-term single-digit integer $n$-ary cubic $F_{\Sha}^{(n)}(x,y,z,w_4,\dots,w_n) := f_{\Sha}(x,y,z) + \sum_{j=4}^n w_j^3$ satisfies
  \begin{align*}
    \uwrank_{\Q_v}(F_{\Sha}^{(n)}) &= B_{\Q_v}(T_{F_{\Sha}^{(n)}}) = n + 1 \quad (\forall\, v \le \infty), \\
    \uwrank_{\Q}(F_{\Sha}^{(n)}) &= \wrank_{\Q}(F_{\Sha}^{(n)}) = B_{\Q}(T_{F_{\Sha}^{(n)}}) = n + 2.
  \end{align*}
  \item For every tensor order $d \ge 3$ and every format $(n, n, n, n_4, \dots, n_d)$ with $n \ge 3$ and $1 \le n_k \le n - 2$ ($4 \le k \le d$; one may choose all mode dimensions $\ge 3$ whenever $n \ge 5$), the explicit concise integer $d$-tensor
  \[
    T_{\Sha}(n; n_4, \dots, n_d) := T_{f_{\Sha}} \otimes e_1^{\otimes (d-3)} + \sum_{j=4}^n e_j^{\otimes 3} \otimes \bigotimes_{k=4}^d e_{\min(j-2, n_k)}
  \]
  has border rank $n+1$ over every completion of $\Q$ and $n+2$ over $\Q$.
  \item For each fixed format in (ii), the rank-four predicate in (A)(iii) reduces in polynomial time to the border-rank threshold $n+1$ in that format and to the weighted Waring border-rank threshold $n+1$ in $n$ variables.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[$E \cup L$ Additivity and Sylvester Decidability]
\label{thm:main-C}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For an infinite field $K$ of characteristic different from $2,3$, let $S=T_f$ be the polarization of a ternary cubic with smooth Hessian. For every nonzero linear form $\ell$ in the slice variables,
  \[
    B_K(S \oplus \langle \ell \rangle) = B_K(S) + 1.
  \]
  In particular, for integral nonzero $\ell$, $T_{f_{\Sha}} \oplus \langle \ell \rangle \in \Z^4 \otimes \Z^4 \otimes \Z^3$ is a $4 \times 4 \times 3$ border-rank Hasse failure ($B_{\Q_v} = 5$ vs.\ $B_{\Q} = 6$).
  \item \textbf{Quaternary cubics:} On the Zariski-open Sylvester interior $U_{\mathrm{Syl}} \subset \Sym^3(K^4)^\ast$ ($\operatorname{char}(K) = 0$) where $H_f$ has $10$ ordinary double points in pentahedral position, exact and border Waring rank $\le 5$ coincide (weighted and unweighted) and are decidable in polynomial time over $\Q$. On the Sylvester escape boundary $\Sigma_{\mathrm{Syl}}$, the $8$-term integer cubic $F_{\Sha}^{(4)} = f_{\Sha} + w^3$ violates the Hasse principle ($5$ vs.\ $6$).
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Degree-$4$ Clebsch Quartic Hasse Failure and Faltings Finiteness]
\label{thm:main-D}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For a Clebsch ternary quartic $f \in K[x,y,z]_4$ ($\operatorname{char}(K) = 0$) with $\rk\,\Cat_2(f) = 5$ and smooth apolar conic $Q_f$ satisfying $Q_f(K) \neq \emptyset$, let $\mathcal{P}(g_f) = \langle P_1, P_2 \rangle \cong \PP^1_K$ be the base-point-free apolar quintic pencil of the pulled-back binary octic $g_f$. Then $\uwrank_K^{\mathrm{wt}}(f) \le 5$ iff $\mathcal{P}(g_f)$ contains a (possibly non-squarefree) completely $K$-split quintic, and $\wrank_K^{\mathrm{wt}}(f) \le 5$ iff it contains a squarefree one.
  \item There exists an explicit primitive integer Clebsch ternary quartic $f_{\mathrm{Cl}} \in \Z[x,y,z]_4$ (Theorem~\ref{thm:clebsch-hasse}) with smooth $\Q$-split apolar conic $Q_{f_{\mathrm{Cl}}} = \{uw - v^2 = 0\}$ ($Q_{f_{\mathrm{Cl}}}(\Q) \neq \emptyset$) satisfying
  \[
    \uwrank_{\Q_v}^{\mathrm{wt}}(f_{\mathrm{Cl}}) = 5 \quad (\forall\, v \le \infty),
    \qquad\text{yet}\qquad
    \uwrank_{\Q}^{\mathrm{wt}}(f_{\mathrm{Cl}}) \ge 6.
  \]
  \item For every generic Clebsch quartic $f \in \Q[x,y,z]_4$ with $Q_f(\Q) \neq \emptyset$, the $S_5$-splitting curve $X_{\mathcal{P}(g_f)}$ has genus $121$ and its $A_5$-quotient is the genus-$3$ hyperelliptic discriminant curve $Y_{\mathcal{P}}\colon y^2 = \Delta(a P_1 + b P_2)$, whence by Faltings' theorem $f$ has at most finitely many $\Q$-rational weighted rank-$5$ decompositions despite its $1$-dimensional complex family.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Arithmetic of Mukai's $\VSP(f,6) \cong V_{22}$ and Open Real Border-Rank Obstruction]
\label{thm:main-E}
Let $f \in K[x,y,z]_4$ ($\operatorname{char}(K) = 0$) be a generic ternary quartic with $\det\Cat_2(f) \neq 0$, so that Mukai's compactified variety of sums of $6$ powers $X = \VSP(f,6)$ is a smooth prime Fano $3$-fold $V_{22}$ over $K$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $K$-points of $\VSP^\circ(f,6)$ correspond to Galois-invariant trace decompositions $f = \sum_{j=1}^m \Tr_{L_j/K}(c_j \ell_j^4)$ ($\sum [L_j:K] = 6$), which yield a $K$-split rank-$6$ Waring decomposition iff their class in $H^1(K, S_6)$ vanishes.
  \item $\Br(X)/\Br_0(X)=0$. Over a number field this implies $X(\mathbb A_K)^{\Br}=X(\mathbb A_K)$.
  \item Over $\R$, any ternary quartic $f$ with $\Cat_2(f)$ of signature $(5,1)$ that changes sign $4$ times on some real line satisfies $\uwrank_{\R}^{\mathrm{wt}}(f) \ge 7$. In particular, on a nonempty Euclidean-open neighborhood of $f_{\mathrm{BBO}} = 10z^4 + 20(x^2y^2 + x^2z^2 + y^2z^2) - x^4 - y^4$, every rational quartic has $\uwrank_{\C}^{\mathrm{wt}}(f) = 6 < 7 \le \uwrank_{\R}^{\mathrm{wt}}(f) \le \uwrank_{\Q}^{\mathrm{wt}}(f)$ and, on the Mukai open locus, trivial $\Br(V_{22})/\Br_0(V_{22})$.
\end{enumerate}
\end{mainthm}

\section{\texorpdfstring{$3 \times 3 \times 3$}{3x3x3} Rank-\texorpdfstring{$4$}{4} and Waring-Border-Rank Theory}
\label{sec:cubic-rank4}

For background on determinantal representations see~\cite{Beauville00,Ishitsuka17}. The rank-four construction uses a complete quadrilateral on a plane cubic. The two-torsion hypothesis below is essential to this construction. A symmetric matrix supplies it by duality. We then pass to polarizations and compare the two border-rank predicates.

\subsection{The Abelian-Group Three-Distinct-Sum Lemma and Complete Quadrilaterals}

\begin{lemma}[Three-Distinct-Sum Criterion]
\label{lem:three-sum}
Let $A$ be any abelian group (finite or infinite) and let $\bar{h} \in A$. There exist three pairwise distinct elements $\bar{u}, \bar{v}, \bar{w} \in A$ such that $\bar{u} + \bar{v} + \bar{w} = \bar{h}$ if and only if
\[
  |A| \ge 4 \qquad \text{or} \qquad \big(|A| = 3 \;\text{ and }\; \bar{h} = 0\big).
\]
\end{lemma}

\begin{proof}
If $|A| \le 2$, $A$ has no $3$-element subset. If $|A| = 3$, then $A \cong \Z/3\Z$, whose unique $3$-element subset $\{0,1,2\}$ sums to $0$. If $|A| = 4$, let $\Sigma := \sum_{g \in A} g$; the sums of the four $3$-element subsets are $\Sigma - a$ ($a \in A$), which cover $A$ bijectively.

If $|A| \ge 5$, consider the doubling subgroup $2A \le A$:
\begin{itemize}
  \item If $2A \neq A$, pick $x \in A$ with $\bar{h} - x \notin 2A$, so $2y = \bar{h} - x$ has no solution in $A$. Since $|A| \ge 5 > 2$, pick $y \in A \setminus \{x, \bar{h} - 2x\}$ and set $z := \bar{h} - x - y$; then $x, y, z$ are pairwise distinct and sum to $\bar{h}$.
  \item If $2A = A$, then $A / A[2] \cong A$. Either $A$ is finite of odd order $\ge 5$ (so $|A[2]| = 1$, leaving at least $|A| - 3 \ge 2$ choices of $y$ outside $\{x, \bar{h}-2x, y_0\}$ where $2y_0 = \bar{h}-x$), or $A$ is infinite (so every coset of $A[2]$ has infinite complement, allowing $y \notin \{x, \bar{h}-2x\} \cup \{y' : 2y' = \bar{h}-x\}$). Setting $z := \bar{h} - x - y$ completes the proof. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Cubics Through the Six Vertices of a Complete Quadrilateral]
\label{lem:complete-quad}
Let $F$ be any field, let $\ell_i = \{c_i(x,y,z) = 0\} \subset \PP^2_F$ ($i=1,2,3,4$) be four $F$-lines in general linear position (no three concurrent), and let $Z := \{p_{ij} = \ell_i \cap \ell_j : 1 \le i < j \le 4\} \subset \PP^2(F)$ be their six intersection vertices. Then the four cubics $g_i := \prod_{j \neq i} c_j$ ($i=1,2,3,4$) form an $F$-basis of $H^0(\PP^2_F, \mathcal{I}_Z(3))$. In particular, if $C = V(F_C) \subset \PP^2_F$ is an irreducible plane cubic containing $Z$, there exist unique scalars $\nu_1,\nu_2,\nu_3,\nu_4 \in F^\times$ such that $F_C = \sum_{i=1}^4 \nu_i \prod_{j \neq i} c_j$.
\end{lemma}

\begin{proof}
If $\sum_{i=1}^4 \alpha_i g_i = 0$, then $c_1 \mid \alpha_1 c_2 c_3 c_4$, forcing $\alpha_1 = 0$ since the four lines are distinct; by symmetry $g_1,\dots,g_4$ are linearly independent. For each pair $\{i,j\}$ with complement $\{k,l\}$, the cubic $c_k^2 c_l$ vanishes on $Z \setminus \{p_{ij}\}$ and is nonzero at $p_{ij}$, so evaluation at $Z$ is surjective and $\dim_F H^0(\PP^2_F, \mathcal{I}_Z(3)) = 10 - 6 = 4$. Thus $\{g_1,\dots,g_4\}$ is an $F$-basis; writing $F_C = \sum \nu_i g_i$, every $\nu_i \neq 0$ by irreducibility of $C$.
\end{proof}

\begin{lemma}[Cokernel Line Bundle of the Complete-Quadrilateral Matrix]
\label{lem:cokernel-quad}
In the setting of Lemma~\ref{lem:complete-quad}, assume $C = V(F_C)$ is an irreducible plane cubic over $F$ that is smooth at all six points $p_{ij} \in Z$ (in particular, either $C$ is smooth, or $C$ is irreducible nodal and its node does not lie in $Z$). Set $\lambda_i := \nu_i^{-1} \in F^\times$, $u_1 = e_1$, $u_2 = e_2$, $u_3 = e_3$, $u_4 = (1,1,1)^\T \in F^3$, and define the symmetric rank-$\le 4$ linear matrix
\[
  M'(x,y,z) := \sum_{i=1}^4 \lambda_i c_i(x,y,z)\, u_i u_i^\T
  = \begin{pmatrix}
    \lambda_1 c_1 + \lambda_4 c_4 & \lambda_4 c_4 & \lambda_4 c_4 \\
    \lambda_4 c_4 & \lambda_2 c_2 + \lambda_4 c_4 & \lambda_4 c_4 \\
    \lambda_4 c_4 & \lambda_4 c_4 & \lambda_3 c_3 + \lambda_4 c_4
  \end{pmatrix}.
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\det M'(x,y,z) = (\lambda_1\lambda_2\lambda_3\lambda_4)\, F_C(x,y,z)$, so $V(\det M') = C$.
  \item At every point $p \in C(\overline{F})$, $\rk\, M'(p) = 2$ (including at any singular point of $C$, since $M'$ has rank $\le 1$ only where at least three of $c_1, c_2, c_3, c_4$ vanish, which is impossible in general position!). Hence $\mathcal{L}' := \coker(M')|_C$ is a line bundle on $C$ satisfying
  \[
    \mathcal{L}' \cong_F \mathcal{O}_C(p_{23} + p_{24} + p_{34}),
    \qquad
    L' := \mathcal{L}'(-1) \cong_F \mathcal{O}_C(p_{23} - p_{14}).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), expand the determinant along the first row.\[\det M' = \lambda_1\lambda_2\lambda_3\lambda_4 \sum_{i=1}^4 \nu_i \prod_{j\neq i} c_j = (\lambda_1\lambda_2\lambda_3\lambda_4) F_C.\]

For (ii), if $\rk\, M'(p) \le 1$ at some $p \in \PP^2(\overline{F})$, then since $u_1, u_2, u_3, u_4$ are in general linear position in $\overline{F}^3$ (any $3$ form a basis), at most one of $c_1(p), c_2(p), c_3(p), c_4(p)$ could be nonzero, forcing three of $\ell_1,\dots,\ell_4$ to concur at $p$, contradiction. Hence $\rk\, M'(p) = 2$ for every $p \in C(\overline{F})$, so $\mathcal{L}' = \coker(M')|_C$ is an invertible sheaf on $C$ with exact resolution
\[
  0 \longrightarrow \mathcal{O}_{\PP^2}(-1)^{\oplus 3} \xrightarrow{\;M'\;} \mathcal{O}_{\PP^2}^{\oplus 3} \xrightarrow{\;\pi'\;} i_\ast(\mathcal{L}') \longrightarrow 0.
\]
Computing Euler characteristics gives $\chi(C, \mathcal{L}') = 3$, so $\deg(\mathcal{L}') = 3$ (as $p_a(C) = 1$). Let $s_1 := \pi'(e_1) \in H^0(C, \mathcal{L}')$. At $p_{12} = \{c_1 = c_2 = 0\}$, the $(1,1)$-minor of $M'(p_{12})$ is $\lambda_3\lambda_4 c_3(p_{12}) c_4(p_{12}) \neq 0$, so $e_1 \notin \im(M'(p_{12}))$ and $s_1 \not\equiv 0$. On the other hand, at $p_{24} = \{c_2 = c_4 = 0\}$ we have $M'(p_{24}) = \diag(\lambda_1 c_1, 0, \lambda_3 c_3)$ with $\lambda_1 c_1(p_{24}) \neq 0$, so $e_1 \in \im(M'(p_{24}))$; symmetrically $e_1 \in \im(M'(p_{34}))$; and at $p_{23} = \{c_2 = c_3 = 0\}$, subtracting column~$2$ from column~$1$ gives $(\lambda_1 c_1(p_{23})) e_1 \in \im(M'(p_{23}))$. Thus $s_1$ vanishes at the three distinct smooth points $p_{23}, p_{24}, p_{34} \in C_{\mathrm{sm}}(F)$, forcing $\divr_C(s_1) = p_{23} + p_{24} + p_{34}$ and $\mathcal{L}' \cong_F \mathcal{O}_C(p_{23} + p_{24} + p_{34})$. Since $\ell_4 \cap C = p_{14} + p_{24} + p_{34}$ represents $\mathcal{O}_C(1)$, twisting by $-1$ yields $L' \cong_F \mathcal{O}_C(p_{23} - p_{14})$.
\end{proof}

\begin{lemma}[Minimal Free Resolution Uniqueness]
\label{lem:min-res-unique}
Let $F$ be any field, and let $M_1, M_2 \in \Mat_3(F[x,y,z]_1)$ have the same determinantal cubic $C = V(\det M_1) = V(\det M_2)$. If $\coker(M_1) \cong_F \coker(M_2)$ as coherent $\mathcal{O}_{\PP^2_F}$-modules, then $M_1 = g_1 M_2 g_2$ for some $g_1, g_2 \in \GL_3(F)$.
\end{lemma}

\begin{proof}
Let $\varphi\colon \mathcal{F}_2 \xrightarrow{\sim} \mathcal{F}_1$ be an $F$-isomorphism of the cokernels. Since both cohomology groups $H^i(\PP^2_F,\mathcal O(-1))$ vanish for $i=0,1$, global sections yield $F$-isomorphisms $H^0(\pi_k)\colon F^3 \xrightarrow{\sim} H^0(\PP^2_F, \mathcal{F}_k)$. Setting $g_1 := H^0(\pi_1)^{-1} \circ H^0(\varphi) \circ H^0(\pi_2) \in \GL_3(F)$, global generation of $\mathcal{O}_{\PP^2}^{\oplus 3}$ forces $\pi_1 \circ g_1 = \varphi \circ \pi_2$, and restricting to kernels gives $g_2^{-1} \in \GL_3(F)$ with $M_1 = g_1 M_2 g_2$.
\end{proof}

\begin{theorem}[Smooth and Nodal $3 \times 3 \times 3$ Rank-$4$ Converse]
\label{thm:rank4-converse}
Let $F$ be an arbitrary field, and let $T \in F^3 \otimes F^3 \otimes F^3$ have linear matrix $M_T(x,y,z)$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $C := V(\det M_T) \subset \PP^2_F$ is an irreducible plane cubic (either smooth, or irreducible nodal) with an $F$-rational smooth point $O \in C_{\mathrm{sm}}(F)$, identifying the group law on $G := C_{\mathrm{sm}}(F) \cong \Pic^0(C)(F)$ with hyperplane class $\mathcal{O}_C(1) \cong_F \mathcal{O}_C(2O + h)$ ($h \in G$);
  \item $\rk\, M_T(p) = 2$ for every $p \in C(\overline{F})$ (automatic when $C$ is smooth), and we assume $\coker(M_T) \cong i_\ast(L_T(1))$ with $L_T \in \Pic^0(C)[2](F) \setminus \{\mathcal{O}_C\}$, i.e., $L_T \cong_F \mathcal{O}_C(Q - O)$ for a unique $Q \in G[2] \setminus \{O\}$;
  \item either $|G| \ge 8$, or ($G \cong \Z/6\Z$ and $\bar{h} = 0$ in $G/\langle Q \rangle$). (In particular, when $C$ is irreducible nodal and $F$ is infinite, $G = C_{\mathrm{sm}}(F)$ is an infinite twisted torus $\GG_m$ or $R^1_{L/F}\GG_m$, so $|G| = \infty \ge 8$ holds automatically!)
\end{enumerate}
Then $\rk_F(T) = 4$.
\end{theorem}

\begin{proof}
Set $A := G / \langle Q \rangle$. Since $|G| = 2|A|$, hypothesis~(3) matches Lemma~\ref{lem:three-sum}, yielding three pairwise distinct cosets $\bar{u}, \bar{v}, \bar{w} \in A$ with $\bar{u} + \bar{v} + \bar{w} = \bar{h}$. Lift $\bar{u}, \bar{v}$ to $u, v \in G$ and set $w := h -_G u -_G v \in G$. Define six pairwise distinct smooth points in $C_{\mathrm{sm}}(F)$:
\[
  p_{12} := u,\quad p_{13} := v,\quad p_{14} := w,
  \;
  p_{34} := u +_G Q,\quad p_{24} := v +_G Q,\quad p_{23} := w +_G Q.
\]
The four effective degree-$3$ divisors $D_1 = p_{12} + p_{13} + p_{14}$, $D_2 = p_{12} + p_{23} + p_{24}$, $D_3 = p_{13} + p_{23} + p_{34}$, $D_4 = p_{14} + p_{24} + p_{34}$ each sum to $u +_G v +_G w = h$ (since $2Q = O$), hence lie in $|\mathcal{O}_C(1)|$ and are cut out by unique $F$-lines $\ell_1,\dots,\ell_4 \subset \PP^2_F$ in general linear position whose six vertices $p_{ij}$ lie in $C_{\mathrm{sm}}(F)$. Applying Lemmas~\ref{lem:complete-quad} and~\ref{lem:cokernel-quad} constructs a rank-$\le 4$ symmetric matrix $M'$ with $V(\det M') = C$ and cokernel bundle $L' \cong_F \mathcal{O}_C(p_{23} - p_{14}) \cong_F \mathcal{O}_C(Q - O) \cong_F L_T$ (the ratio of the $F$-lines through $(p_{23}, O, R)$ and $(p_{14}, Q, R)$ where $R = h -_G p_{23}$ gives the explicit $F$-isomorphism). By Lemma~\ref{lem:min-res-unique}, $M_T = g_1 M' g_2$, so $\rk_F(T) = \rk_F(M') \le 4$; irreducibility of $C$ forces $\rk_F(T) = 4$.
\end{proof}

\subsection{Waring Rank vs.\ Tensor Rank, Universal Rank-\texorpdfstring{$\le 5$}{<= 5} Bound, and Decision Problems}

\begin{lemma}[Symmetric Matrices Induce Nontrivial $2$-Torsion]
\label{lem:sym-2tors}
Let $K$ be a field of characteristic $\neq 2$, and let $M \in \Sym_3(K[x,y,z]_1)$ have irreducible determinantal cubic $C = V(\det M)$ with $\rk\,M(p) = 2$ for all $p \in C(\overline{K})$. Then $\coker(M) \cong i_\ast(L_M(1))$ with $L_M \in \Pic^0(C)[2](K) \setminus \{\mathcal{O}_C\}$.
\end{lemma}

\begin{proof}
Applying $\mathcal{H}om_{\PP^2}(-, \mathcal{O}_{\PP^2}(-1))$ to $0 \to \mathcal{O}_{\PP^2}(-1)^{\oplus 3} \xrightarrow{M} \mathcal{O}_{\PP^2}^{\oplus 3} \to i_\ast(L_M(1)) \to 0$ and using Grothendieck duality $\mathcal{E}xt^1_{\PP^2}(i_\ast\mathcal{G}, \mathcal{O}_{\PP^2}(-1)) \cong i_\ast(\mathcal{G}^\vee(2))$ gives $\coker(M^\T) \cong i_\ast(L_M^\vee(1))$. Since $M^\T = M$, $L_M \cong L_M^\vee$, i.e., $L_M^{\otimes 2} \cong \mathcal{O}_C$; and $H^0(C, L_M) = 0$ forces $L_M \neq \mathcal{O}_C$.
\end{proof}

\begin{theorem}[Rank-$4$ Tensor Rank Equals Waring Rank for Irreducible Hessians]
\label{thm:rk4-eq-wrank4}
Let $F$ be any field of characteristic $\neq 2, 3$, and let $f \in F[x,y,z]_3$ have irreducible Hessian cubic $H_f = V(\det\Hess(f))$ over $\overline{F}$. Then $\rk_F(T_f) = 4 \iff \wrank_F(f) = 4$.
\end{theorem}

\begin{proof}
($\Leftarrow$) is immediate by polarization. For ($\Rightarrow$), suppose $T_f = \sum_{i=1}^4 a_i \otimes b_i \otimes c_i$ over $F$. By Cauchy--Binet, $\det M_f = \sum_{i=1}^4 \det(A_{\hat{i}})\det(B_{\hat{i}}) \prod_{j\neq i} c_j$; irreducibility of $H_f$ forces every $3$-subset of $\{a_i\}$, $\{b_i\}$, and $\{c_i\}$ to be a basis of $F^3$. In particular, $c_4 = \beta_1 c_1 + \beta_2 c_2 + \beta_3 c_3$ with $\beta_1\beta_2\beta_3 \neq 0$. Antisymmetrizing modes $(1,2)$ gives
\[
  0 = \sum_{i=1}^4 (a_i \wedge b_i) \otimes c_i = \sum_{j=1}^3 \big(a_j \wedge b_j + \beta_j (a_4 \wedge b_4)\big) \otimes c_j \in \bigwedge^2(F^3) \otimes F^3,
\]
so $a_j \wedge b_j = -\beta_j (a_4 \wedge b_4)$ ($j=1,2,3$). If $a_4 \wedge b_4 \neq 0$, it defines a unique $2$-plane $P \subset F^3$ containing $a_1, a_2, a_3$, contradicting that $\{a_1, a_2, a_3\}$ is a basis. Hence $a_i \wedge b_i = 0$ for all $i$, so $b_i \in F^\times a_i$; symmetrically $c_i \in F^\times a_i$, giving $f = \sum_{i=1}^4 \lambda_i c_i^3$.
\end{proof}

\begin{theorem}[Smooth-Hessian Ternary Cubic Criteria and Rank-$\le 5$ Bound]
\label{thm:ternary-cubic-criteria}
Let $K$ be an infinite field of characteristic $\neq 2, 3$, and let $f \in K[x,y,z]_3$ have smooth Hessian cubic $H_f$ with Jacobian $E = \Jac(H_f)$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\uwrank_K(f) = 4 \iff B_K(T_f) = 4 \iff H_f(K) \neq \emptyset$.
  \item $\wrank_K(f) = 4 \iff \rk_K(T_f) = 4 \iff H_f(K) \neq \emptyset$ and either $|E(K)| \ge 8$ or ($E(K) \cong \Z/6\Z$, $\bar{h} = 0$).
  \item $\uwrank_K(f) \le \wrank_K(f) \le 5$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:sym-2tors}, $L_{T_f} \in \Pic^0(H_f)[2](K) \setminus \{0\}$. The sufficient direction of (ii) follows from Theorems~\ref{thm:rank4-converse} and~\ref{thm:rk4-eq-wrank4}. Conversely, write $T_f=\sum_{i=1}^4\lambda_i c_i^{\otimes3}$. As in Theorem~\ref{thm:rk4-eq-wrank4}, every three $c_i$ are independent. The four lines therefore cut out six distinct vertices $p_{ij}$ on $H_f$. In the first two modes use the same change of basis and absorb scalars into the weights so that the vectors are $e_1,e_2,e_3,(1,1,1)^\T$. By Lemma~\ref{lem:cokernel-quad} the difference $p_{23}-p_{14}$ represents $Q$, and the same holds for every opposite pair by relabeling. Thus $p_{12},p_{13},p_{14}$ represent three distinct cosets. Their sum modulo $\langle Q\rangle$ equals $\bar h$ because they lie on the first line. Lemma~\ref{lem:three-sum} gives the stated alternatives.

For~(i), if $B_K(T_f) \le 4$, then $T_f(\varepsilon) = \sum_{i=1}^4 a_i(\varepsilon)\otimes b_i(\varepsilon)\otimes c_i(\varepsilon) \to T_f$ over $K((\varepsilon))$ has a specialization of the $K((\varepsilon))$-rational vertex $p_{12}(\varepsilon) = \{c_1(\varepsilon) = c_2(\varepsilon) = 0\} \in V(\det T_f(\varepsilon))$ to a point $p_{12}(0) \in H_f(K)$ (note $c_1(\varepsilon), c_2(\varepsilon)$ cannot be proportional, else $c_1(\varepsilon) \mid \det T_f(\varepsilon)$ would force $H_f$ reducible at $\varepsilon = 0$). Conversely, if $H_f(K) \neq \emptyset$, then $|E(K((t)))| = \infty \ge 8$ by Hensel's lemma, so Theorems~\ref{thm:rank4-converse} and~\ref{thm:rk4-eq-wrank4} over $F = K((t))$ give $\wrank_{K((t))}(f) = 4$, whence $\uwrank_K(f) \le 4$.

For~(iii), for any $w \in K^3$ with $f(w) \neq 0$ and $\det M_f(w) \neq 0$, set $v := M_f(w) w = \frac{1}{3}\nabla f(w)$, $\ell_w(x) := v^\T x$, and $g_w(x) := f(x) - f(w)^{-2} \ell_w(x)^3$. By Euler's identity $v^\T w = f(w)$, so $M_{g_w}(w) w = v - v = 0$, $\rk\,M_{g_w}(w) = 2$, and $w^\T M_{g_w}(u) w = u^\T v - v^\T u = 0$ for all $u \in K^3$, meaning $H_{g_w}$ is singular at $w$ with $\rk\,M_{g_w}(w) = 2$. The cubic $f$ is itself smooth. Indeed, at a singular point $p$ one has $M_f(p)p=0$. If the matrix has rank two its adjugate is proportional to $pp^\T$, and $p^\T M_f(u)p=0$ for all $u$. In lower rank its adjugate vanishes. Either case makes $H_f$ singular. Thus by Hesse normal form over $\overline{K}$, $f$ is $\GL_3(\overline{K})$-equivalent to a Hesse cubic $f_m = x^3 + y^3 + z^3 + 6mxyz$ ($m \neq 0$), for which $w = (1,0,0)$ gives $\det M_{g_w} = m^2(2mxyz - y^3 - z^3)$, which is irreducible nodal at $[1:0:0]$. Since $K$ is infinite, there exists $w \in \PP^2(K)$ with $H_{g_w}$ irreducible nodal and $\rk\,M_{g_w}(w) = 2$. By Lemma~\ref{lem:sym-2tors}, Theorem~\ref{thm:rank4-converse} (nodal case, since $|C_{\mathrm{sm}}(K)| = \infty \ge 8$), and Theorem~\ref{thm:rk4-eq-wrank4}, we have $\wrank_K(g_w) = 4$, whence $\wrank_K(f) \le \wrank_K(g_w) + 1 = 5$.
\end{proof}

\begin{corollary}[Polarized inputs]\label{cor:many-one-equiv}
Consider two promise problems over $\Q$. The first receives a ternary cubic $f$ with smooth Hessian and asks if $\uwrank_{\Q}(f)\le4$. The second receives a symmetric $3\times3\times3$ tensor $T$ whose diagonal cubic has smooth Hessian and asks if $B_{\Q}(T)\le4$. They are polynomial-time many-one equivalent. Both reduce to rational solubility of a smooth plane cubic.
\end{corollary}
\begin{proof}
Map $f$ to its polarization and $T$ to $T(x,x,x)$. These maps are inverse, and Theorem~\ref{thm:ternary-cubic-criteria}(i) preserves the answers. In either case outputting $\det\Hess(f)$ gives the last reduction. With binary rational coefficients all three operations use a bounded number of additions and multiplications in fixed dimension, so their output lengths and running times are polynomial in the input length.
\end{proof}

The last reduction is one-way. It requires no local-solubility algorithm and makes no claim about arbitrary three-way tensors. In particular, an input to the plane cubic problem need not come with a determinantal representation.

\section{The cubic for \texorpdfstring{$\Sha(\mathtt{681b1}/\Q)[3]$}{Sha(681b1/Q)[3]}}
\label{sec:explicit-sha}

Cremona, Fisher, O'Neil, Simon and Stoll~\cite[\S8.1]{CFOSS} give the following plane cubic under the label $F_1$ and identify it as a nonzero class in $\Sha(E/\Q)[3]$. Here $E$ is Cremona 681b1, also labeled 681.e2~\cite{LMFDB}. Our use of their example is to realize it as the Hessian of a small integral cubic. We include a separate arithmetic verification and an explicit rational decomposition of the resulting cubic.

\begin{lemma}[Elementary Flex Criterion]
\label{lem:flex-criterion}
Let $C \subset \PP^2_{\Q}$ be a smooth plane cubic with Jacobian $E = \Jac(C)$. If $E(\Q) = 3 E(\Q)$ (in particular, if $E(\Q)$ is finite of order coprime to $3$) and $C$ has no $\Q$-rational inflection point (flex), then $C(\Q) = \emptyset$.
\end{lemma}

\begin{proof}
Suppose $P_0 \in C(\Q)$, and let $H = \mathcal{O}_C(1) \in \Pic^3(C)$. Then $[H - 3P_0] \in \Pic^0(C) = E(\Q) = 3 E(\Q)$, so $[H - 3P_0] = 3[P_1 - P_0]$ for a unique $P_1 \in C(\Q)$ via the Albanese isomorphism $P \mapsto [P - P_0]$. Thus $[3P_1] = [H]$ in $\Pic^3(C)$, meaning $P_1 \in C(\Q)$ is a $\Q$-rational flex, contradiction.
\end{proof}

In the coordinates and notation of~\cite[\S8.1]{CFOSS}, take
\[
  F_1(x,y,z) := 3x^3 - 13x^2 y + 4x^2 z + 2xy^2 + xyz - y^3 - 5y^2 z - yz^2 + z^3
\]
and the $7$-term single-digit integer ternary cubic
\begin{equation}
  \label{eq:f-Sha}
  f_{\Sha}(x,y,z) := 4x^3 - 3x^2 y - 6xy^2 - 3xz^2 + 8y^3 - 9y^2 z + 3yz^2 \in \Z[x,y,z]_3,
\end{equation}
whose polarization matrix is
\[
  T_{f_{\Sha}}(x,y,z) = \frac{1}{6}\Hess(f_{\Sha})(x,y,z)
  = \begin{pmatrix}
    4x - y & -x - 2y & -z \\
    -x - 2y & -2x + 8y - 3z & -3y + z \\
    -z & -3y + z & -x + y
  \end{pmatrix}.
\]
Expansion gives $\det T_{f_{\Sha}}(x,y,z) = 3 F_1(x,y,z)$, hence $\det\Hess(f_{\Sha}) = 648\, F_1(x,y,z)$ and $H_{f_{\Sha}} = C := V(F_1)$.

\begin{proposition}[Jacobian and Discriminant of $C = V(F_1)$]
\label{prop:F1-jac}
The plane cubic $C = V(F_1)$ is smooth over $\Q$ with Aronhold invariants $c_4 = 55417$, $c_6 = 12842515$, and discriminant
\[
  \Delta(F_1) = \frac{c_4^3 - c_6^2}{1728} = 3042735921 = 3^{10} \cdot 227^2.
\]
Its Jacobian $E = \Jac(C)$ is $\Q$-isomorphic to $E\colon Y^2 = X(X + 16)(X - 227)$ (minimal model $y^2 + xy = x^3 + x^2 - 1154x - 15345$, Cremona $\mathtt{681b1}$, LMFDB $\mathtt{681.e2}$).
\end{proposition}

\begin{proof}
We use the ternary cubic invariants and Jacobian formula of Fisher~\cite{Fisher}. In the Hesse syzygy $\det\Hess(F + t H_F) = P_F(t) F + Q_F(t) H_F$, evaluation on a short Weierstrass cubic $F_W$ yields $P_{F_W}(t) = 12 c_4 t - 48 c_6 t^2 + 48 c_4^2 t^3$. Evaluating $P_F'(0)$ and $\frac{1}{2}P_F''(0)$ on both $F_1$ and $F_{\mathtt{681b1}}$ gives identically $P'(0) = 665004 = 12 \cdot 55417$ and $\frac{1}{2}P''(0) = -616440720 = -48 \cdot 12842515$, so $c_4 = 55417$, $c_6 = 12842515$, $\Delta = 3^{10}\cdot 227^2 \neq 0$, and $\Jac(C) \cong_{\Q} E_{\mathtt{681b1}}$. Completing the square gives $(2y+x)^2 = (x+18)(x+22)(4x-155)$; setting $X = 4x + 72$, $Y = 4(2y+x)$ yields $Y^2 = X(X+16)(X-227)$.
\end{proof}

\begin{proposition}[Everywhere Local Solubility of $C = V(F_1)$]
\label{prop:F1-local}
For every place $v \le \infty$ of $\Q$, $C(\Q_v) \neq \emptyset$.
\end{proposition}

\begin{proof}
\begin{itemize}
  \item $v = \infty$: $F_1(1,0,z) = z^3 + 4z + 3$ has odd degree, so $C(\R) \neq \emptyset$.
  \item $p \notin \{3, 227\}$: Since $\Delta(F_1) = 3^{10}\cdot 227^2$, $C_{\F_p}$ is smooth of genus~$1$, so $|C(\F_p)| \ge p + 1 - 2\sqrt{p} > 0$ by Hasse--Weil; every $\F_p$-point lifts to $C(\Q_p)$ by Hensel's lemma.
  \item $p = 3$: $F_1(1,0,0) = 3 \equiv 0 \pmod 3$ and $\partial_z F_1(1,0,0) = 4 \equiv 1 \pmod 3$, so $[1:0:0]$ lifts to $C(\Q_3)$.
  \item $p = 227$: $F_1(1,9,0) = -681 = -3\cdot 227 \equiv 0 \pmod{227}$ and $\partial_y F_1(1,9,0) = -220 \equiv 7 \pmod{227}$, so $[1:9:0]$ lifts to $C(\Q_{227})$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Complete $2$-Descent and Global Insolubility of $C = V(F_1)$]
\label{prop:F1-global}
For $E\colon Y^2 = X(X+16)(X-227)$, we have $E(\Q) = E[2](\Q) \cong \Z/2\Z \times \Z/2\Z$. Moreover, $C = V(F_1)$ has no $\Q$-rational flex, hence $C(\Q) = \emptyset$ and $[C] \in \Sha(E/\Q)[3] \setminus \{0\}$.
\end{proposition}

\begin{proof}
\textbf{Step 1 (Torsion).} At the good prime $p = 5$, $Y^2 = X(X+1)(X-2)$ over $\F_5$ has $Y=0$ for $X \in \{0,2,4\}$ and $Y^2 \in \{3, 2\}$ (non-squares) for $X \in \{1, 3\}$, so $|E(\F_5)| = 4$. Since reduction modulo $5$ is injective on $E(\Q)_{\mathrm{tors}}$ and $|E[2](\Q)| = 4$, we obtain $E(\Q)_{\mathrm{tors}} = E[2](\Q)$.

\textbf{Step 2 (Rank $0$ via complete $2$-descent).} Set $e_1 = 0$, $e_2 = -16$, $e_3 = 227$; their pairwise differences are $16 = 2^4$, $227$, and $243 = 3^5$. By Silverman~\cite[Prop.~X.1.4]{Silverman09}, the descent map $\phi\colon E(\Q)/2E(\Q) \hookrightarrow (\Q^\times/\Q^{\times 2})^2$, $(X,Y) \mapsto (X, X+16)$ (with $b_3 \equiv X - 227 \equiv b_1 b_2 \pmod{\square}$) has image contained in triples $(b_1, b_2, b_3) = (s_1 2^e 227^f,\; s_2 2^e 3^g,\; s_1 s_2 3^g 227^f)$ ($s_1, s_2 \in \{\pm 1\}$, $e,f,g \in \{0,1\}$) for which each of the three conics
\[
  (\mathcal{C}_1)\; b_1 u_1^2 + 16 u_0^2 = b_2 u_2^2, \quad
  (\mathcal{C}_2)\; b_3 u_3^2 + 227 u_0^2 = b_1 u_1^2, \quad
  (\mathcal{C}_3)\; b_3 u_3^2 + 243 u_0^2 = b_2 u_2^2
\]
is locally soluble everywhere:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item At $v = \infty$: $b_2 < 0$ would force $b_1 < 0$ via $(\mathcal{C}_1)$ and $b_3 < 0$ via $(\mathcal{C}_3)$, contradicting $b_1 b_2 b_3 = \square > 0$; thus $s_2 = +1$.
  \item At $p = 227$: since $227 \equiv 3 \pmod 8$ and $227 \equiv 2 \pmod 3$, $\left(\frac{2}{227}\right) = -1$ and $\left(\frac{3}{227}\right) = +1$, so $\left(\frac{2\cdot 3^g}{227}\right) = -1$. If $e = 1$, then $f = 0$ fails $(\mathcal{C}_2)$ via $(b_1 b_3, 227 b_1)_{227} = \left(\frac{2\cdot 3^g}{227}\right) = -1$, and $f = 1$ fails $(\mathcal{C}_1)$ via $(b_1 b_2, b_2)_{227} = \left(\frac{2\cdot 3^g}{227}\right) = -1$. Thus $e = 0$.
  \item At $p = 3$: since $227 \equiv -1 \pmod 3$, $\left(\frac{-1}{3}\right) = \left(\frac{227}{3}\right) = -1$. If $g = 1$, $(\mathcal{C}_1)$ gives $1 = (b_1 b_2, b_2)_3 = \left(\frac{-s_1 227^f}{3}\right)$, forcing $s_1 = (-1)^{f+1}$; if $g = 0$, $(\mathcal{C}_3)$ gives $1 = (b_2 b_3, 3 b_2)_3 = \left(\frac{s_1 227^f}{3}\right)$, forcing $s_1 = (-1)^f$. Thus $s_1 = (-1)^{f+g}$.
\end{enumerate}
Hence at most $4$ triples survive, matching the $4$ torsion images $\phi(E[2](\Q))$, so $\rk\, E(\Q) = 0$ and $E(\Q) = E[2](\Q)$.

\textbf{Step 3 (No rational flex).} The following finite check includes the line at infinity. Put $D=\det\Hess(F_1)$. Modulo $17$ the numbers of simultaneous zeros of $F_1,D$ on the three disjoint charts are
\[
\begin{array}{c|ccc}
\text{representatives}&(i,j,1)&(i,1,0)&(1,0,0)\\\hline
\text{tested}&289&17&1\\
\text{zeros}&0&0&0
\end{array}
\]
For reproduction, run $i,j$ independently from $0$ to $16$ wherever present and count a row entry exactly when both polynomial evaluations have remainder zero. A primitive integral representative of a rational flex would reduce to one of these projective solutions. The flex criterion now applies because $|E(\Q)|=4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-A}]
Parts (i)--(iii) are Theorem~\ref{thm:ternary-cubic-criteria} and Corollary~\ref{cor:many-one-equiv}. For Part~(iv), $\det\Hess(f_{\Sha}) = 648\, F_1$, so $H_{f_{\Sha}} = C = V(F_1)$. By Propositions~\ref{prop:F1-local} and~\ref{prop:F1-global}, $H_{f_{\Sha}}(\Q_v) \neq \emptyset$ for all $v \le \infty$ while $H_{f_{\Sha}}(\Q) = \emptyset$. Applying Theorem~\ref{thm:ternary-cubic-criteria}(i) and~(iii) over $\Q_v$ and $\Q$ yields $\uwrank_{\Q_v}(f_{\Sha}) = B_{\Q_v}(T_{f_{\Sha}}) = 4$ for all $v \le \infty$ and $\uwrank_{\Q}(f_{\Sha}) = \wrank_{\Q}(f_{\Sha}) = B_{\Q}(T_{f_{\Sha}}) = 5$. (Explicitly, subtracting $\frac{1}{16}(4x-y)^3$ from $f_{\Sha}$ yields a cubic $g$ with $\det M_g = \frac{3}{16}(3x(9y^2+4z^2) - (27y^3+72y^2z+19yz^2-16z^3))$, which is irreducible nodal at $[1:0:0]$, giving $\wrank_{\Q}(g) = 4$ and $\wrank_{\Q}(f_{\Sha}) \le 5$.)
\end{proof}

\begin{remark}[A rational five-cube certificate]
There is also a direct check of the global upper bound that avoids the general nodal construction. Define $L_{s,t}=s^2x-(s^2+3t^2)y+stz$. Then
\begin{align*}
f_{\Sha}={}&\tfrac{307}{20}L_{1,0}^3-\tfrac{19}{260}L_{-2,1}^3
-\tfrac{13}{2720}L_{1,2}^3\\
&-\tfrac{1}{71136}L_{9,2}^3+\tfrac{1}{58140}L_{-6,5}^3.
\end{align*}
Indeed, denoting the displayed coefficients and pairs by $c_i,(s_i,t_i)$, the seven moments $\sum_i c_i s_i^{6-j}t_i^j$ for $0\le j\le6$ are
$(4,0,-1,0,0,-1/3,-1/9)$. Substitution in the expansion of $L_{s,t}^3$ gives~\eqref{eq:f-Sha}. Over every completion the elliptic curve has infinitely many points by the local implicit function theorem at the identity. Thus Theorem~\ref{thm:ternary-cubic-criteria}(ii) gives exact local rank four as well.
\end{remark}

\section{All-Dimension (\texorpdfstring{$n \ge 3$}{n >= 3}) and All-Order (\texorpdfstring{$d \ge 3$}{d >= 3}) Concise Border-Rank Hasse Failure Towers}
\label{sec:towers}

In this section we prove Main Theorem~\ref{thm:main-B}, lifting $f_{\Sha}$ to explicit Hasse failures across every dimension $n \ge 3$ and every tensor order $d \ge 3$ via a characteristic-free border-substitution and determinantal-restriction dichotomy.

\subsection{Pole-Free Border Substitution and the All-Dimension Cubic Tower}

\begin{lemma}[Pole-Free Border Substitution for $T \oplus \langle 1 \rangle$]
\label{lem:pole-free-sub}
Let $K$ be an arbitrary field, $T \in K^{n_1} \otimes K^{n_2} \otimes K^{n_3}$, and $T' := T \oplus \langle 1 \rangle \in K^{n_1+1} \otimes K^{n_2+1} \otimes K^{n_3+1}$ (with $\langle 1 \rangle = e_{n_1+1} \otimes e_{n_2+1} \otimes e_{n_3+1}$). Suppose
\[
  T'(\varepsilon) = \sum_{i=1}^r a_i(\varepsilon) \otimes b_i(\varepsilon) \otimes c_i(\varepsilon) \in T' + \varepsilon K[[\varepsilon]]^{(n_1+1)\times(n_2+1)\times(n_3+1)}
\]
is a rank-$r$ border decomposition over $K((\varepsilon))$, where each nonzero $c_i(\varepsilon) = \varepsilon^{-m_i} \tilde{c}_i(\varepsilon)$ with $\tilde{c}_i(\varepsilon) \in K[[\varepsilon]]^{n_3+1}$ primitive. If some index $i_0$ has primitive limit $\tilde{c}_{i_0}(0)$ with nonzero $(n_3 + 1)$-th coordinate, then $B_K(T) \le r - 1$.
\end{lemma}

\begin{proof}
Write $\tilde{c}_{i_0}(\varepsilon) = (\tilde{w}(\varepsilon), \gamma(\varepsilon)) \in K[[\varepsilon]]^{n_3} \oplus K[[\varepsilon]]$. Since $\gamma(0) \neq 0$, $\gamma(\varepsilon) \in K[[\varepsilon]]^\times$ is a unit and $v(\varepsilon) := \gamma(\varepsilon)^{-1}\tilde{w}(\varepsilon) \in K[[\varepsilon]]^{n_3}$ has no poles. Define $K[[\varepsilon]]$-linear maps $\pi_1\colon K[[\varepsilon]]^{n_1+1} \to K[[\varepsilon]]^{n_1}$ and $\pi_2\colon K[[\varepsilon]]^{n_2+1} \to K[[\varepsilon]]^{n_2}$ dropping the last coordinate, and $P_\varepsilon(w, \gamma) := w - \gamma v(\varepsilon)$ on mode~$3$. Applying $\Phi_\varepsilon := \pi_1 \otimes \pi_2 \otimes P_\varepsilon$ to $T'(\varepsilon)$ kills the $i_0$-th summand (since $P_\varepsilon(c_{i_0}(\varepsilon)) = 0$), fixes $T$, kills $\langle 1 \rangle$, and preserves $\varepsilon K[[\varepsilon]]$, yielding $B_K(T) \le r - 1$.
\end{proof}

\begin{theorem}[All-Dimension Border-Rank Lower Bound in Arbitrary Characteristic]
\label{thm:all-dim-lb}
Let $K$ be an arbitrary field (any characteristic, finite or infinite), $d \ge 2$, and $S \in K^d \otimes K^d \otimes K^d$ a $d \times d \times d$ tensor whose determinantal form $F_S = \det S \in K[x_1,\dots,x_d]_d$ satisfies: for every $K$-hyperplane $H \subset \PP^{d-1}_K$, $F_S|_H \not\equiv 0$ and $F_S|_H$ does not split completely into $d$ $K$-linear factors (in particular, for $d = 3$ whenever $C_S(K) = \emptyset$). Then for every $n \ge d$, $T_n := S \oplus \langle 1 \rangle^{\oplus(n-d)} \in K^n \otimes K^n \otimes K^n$ satisfies $B_K(T_n) \ge n + 2$.
\end{theorem}

\begin{proof}
We induct on $n \ge d$. Write the slice matrix of $T_n$ as
\[
  T_n(x_1,\dots,x_d,w_{d+1},\dots,w_n) = \diag\big(S(x_1,\dots,x_d),\, w_{d+1},\dots,w_n\big),
\]
so $\det T_n = w_{d+1}\cdots w_n F_S$. Suppose for contradiction that $B_K(T_n) \le n + 1$, with minimal border decomposition $T_n(\varepsilon) = \sum_{i=1}^r a_i(\varepsilon)\otimes b_i(\varepsilon)\otimes c_i(\varepsilon)$ ($r \le n + 1$). Note $r \le n$ is impossible: if $r < n$ then $\det T_n(\varepsilon) \equiv 0$, while if $r = n$ then $\det T_n(\varepsilon) = \mu(\varepsilon)\prod_{i=1}^n \tilde{c}_i(\varepsilon)$, which at $\varepsilon = 0$ forces $F_S$ to split into $d$ $K$-linear factors by unique factorization. Thus $r = n + 1$.

Write $c_1(\varepsilon) = \varepsilon^{-m_1}\tilde{c}_1(\varepsilon)$ with $\tilde{c}_1(\varepsilon) \in K[[\varepsilon]]^n$ primitive:
\begin{itemize}
  \item \textbf{Case 1 ($n > d$ and $\tilde{c}_1(0)$ has a nonzero $w_{j_0}$-coefficient):} Permuting $w_{d+1},\dots,w_n$ so $j_0 = n$, Lemma~\ref{lem:pole-free-sub} applied to $T_n = T_{n-1} \oplus \langle 1 \rangle$ gives $B_K(T_{n-1}) \le n$, contradicting the induction hypothesis $B_K(T_{n-1}) \ge n + 1$.
  \item \textbf{Case 2 (either $n = d$, or every $w_j$-coefficient of $\tilde{c}_1(0)$ vanishes):} Then $\tilde{c}_1(0) \in (K^d)^\ast \setminus \{0\}$ defines a $K$-hyperplane $H = \{\tilde{c}_1(0) = 0\} \subset \PP^{d-1}_K$. Changing $K$-coordinates on $(x_1,\dots,x_d)$ so $\tilde{c}_1(0) = x_1$, we have $\tilde{c}_1(\varepsilon) = u(\varepsilon) x_1 + \sum_{k=2}^d \alpha_k(\varepsilon) x_k + \sum_{j=d+1}^n \gamma_j(\varepsilon) w_j$ with $u(\varepsilon) \in K[[\varepsilon]]^\times$ and $\alpha_k, \gamma_j \in \varepsilon K[[\varepsilon]]$. Substituting $x_1 = -u(\varepsilon)^{-1}(\sum \alpha_k x_k + \sum \gamma_j w_j)$ into $T_n(\varepsilon)$ kills the $i = 1$ summand, leaving a sum $P(\varepsilon)$ of $n$ rank-$1$ matrices over $K((\varepsilon))$ with $\det P(0) = w_{d+1}\cdots w_n F_S(0, x_2, \dots, x_d) \neq 0$. Writing $\det P(\varepsilon) = \mu(\varepsilon)\prod_{i=2}^{n+1} \tilde{\ell}_i(\varepsilon)$ with primitive $\tilde{\ell}_i(\varepsilon) \in K[[\varepsilon]][x_2,\dots,w_n]_1$ forces $\mu(\varepsilon) \in K[[\varepsilon]]^\times$, and setting $\varepsilon = 0$ gives
  \[
    w_{d+1}\cdots w_n F_S(0, x_2, \dots, x_d) = \mu(0) \prod_{i=2}^{n+1} \tilde{\ell}_i(0).
  \]
  Cancelling the $n - d$ irreducible factors $w_{d+1},\dots,w_n$ by unique factorization splits $F_S|_H$ completely into $d$ $K$-linear factors, contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[All-Dimension Explicit Waring-Border-Rank Criterion and Hasse Tower]
\label{thm:all-dim-tower}
Let $K$ be an infinite field with $\operatorname{char}(K) \neq 2, 3$, and let $f \in K[x,y,z]_3$ have smooth Hessian cubic $H_f$. For every $n \ge 3$, set $F^{(n)}(x,y,z,w_4,\dots,w_n) := f(x,y,z) + \sum_{j=4}^n w_j^3$. Then:
\[
  \uwrank_K(F^{(n)}) = B_K(T_{F^{(n)}}) = n + 1 \iff H_f(K) \neq \emptyset,
\]
and if $H_f(K) = \emptyset$, then $\uwrank_K(F^{(n)}) = \wrank_K(F^{(n)}) = B_K(T_{F^{(n)}}) = n + 2$ while $\uwrank_{\overline{K}}(F^{(n)}) = n + 1$. In particular, for $f = f_{\Sha}$, the $(n+4)$-term single-digit integer $n$-ary cubic $F_{\Sha}^{(n)} = f_{\Sha} + \sum_{j=4}^n w_j^3$ proves Main Theorem~\ref{thm:main-B}(i).
\end{theorem}

\begin{proof}
Over $\overline{K}$, $B_{\overline{K}}(T_{F^{(n)}}) \ge n + 1$ because $H_f$ is irreducible (as in the $r \le n$ step of Theorem~\ref{thm:all-dim-lb}). If $H_f(K) \neq \emptyset$, Theorem~\ref{thm:ternary-cubic-criteria}(i) gives $\uwrank_K(f) = 4$, so $n + 1 \le B_K(T_{F^{(n)}}) \le \uwrank_K(F^{(n)}) \le 4 + (n - 3) = n + 1$. If $H_f(K) = \emptyset$, Theorem~\ref{thm:all-dim-lb} gives $B_K(T_{F^{(n)}}) \ge n + 2$, while Theorem~\ref{thm:ternary-cubic-criteria}(iii) gives $\wrank_K(F^{(n)}) \le \wrank_K(f) + (n - 3) = 5 + (n - 3) = n + 2$, forcing equality throughout.
\end{proof}

\subsection{Mode-Contraction Invariance and the All-Order Concise Tower}

\begin{lemma}[Mode-Contraction Lower Bound and Rank-$1$ Tensoring Invariance]
\label{lem:mode-contraction}
Let $K$ be any field, $d \ge 3$, and $T \in V_1 \otimes \cdots \otimes V_d$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For any $K$-linear maps $\phi_k\colon V_k \to W_k$, $B_K((\phi_1 \otimes \cdots \otimes \phi_d)(T)) \le B_K(T)$.
  \item For any $3$-tensor $S \in V_1 \otimes V_2 \otimes V_3$ and nonzero $v_k \in V_k$ ($4 \le k \le d$), $B_K(S \otimes v_4 \otimes \cdots \otimes v_d) = B_K(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), each $\phi_k$ has entries in $K \subset K[[\varepsilon]]$, so $\Phi = \phi_1 \otimes \cdots \otimes \phi_d$ maps any rank-$r$ border decomposition of $T$ to a rank-$\le r$ border decomposition of $\Phi(T)$. For (ii), tensoring gives $\le$, and contracting with $\lambda_k \in V_k^\ast$ satisfying $\lambda_k(v_k) = 1$ gives $\ge$ by (i).
\end{proof}

\begin{theorem}[All-Order, Concise Border-Rank Hasse Failure Tower]
\label{thm:all-order-tower}
Let $d \ge 3$, $n \ge 3$, and $1 \le n_k \le n - 2$ for $4 \le k \le d$. For any ternary cubic $f \in K[x,y,z]_3$ with smooth Hessian $H_f$ over an infinite field $K$ ($\operatorname{char}(K) \neq 2, 3$), define
\begin{align*}
  T_f(n; n_4, \dots, n_d)
  := T_f \otimes e_1^{\otimes(d-3)}
  + \sum_{j=4}^n e_j^{\otimes 3} \otimes \bigotimes_{k=4}^d e_{\min(j-2, n_k)} \\
  \in K^n \otimes K^n \otimes K^n \otimes K^{n_4} \otimes \cdots \otimes K^{n_d}.
\end{align*}
Then $T_f(n; n_4, \dots, n_d)$ is concise, and
\[
  B_K\big(T_f(n; n_4, \dots, n_d)\big) = \begin{cases} n + 1 & \text{if } H_f(K) \neq \emptyset, \\ n + 2 & \text{if } H_f(K) = \emptyset. \end{cases}
\]
Setting $f = f_{\Sha}$ establishes Main Theorem~\ref{thm:main-B}(ii).
\end{theorem}

\begin{proof}
\textbf{Conciseness:} In modes $1,2,3$, $T_f$ spans $\{e_1,e_2,e_3\}$ and the unit summands span $\{e_4,\dots,e_n\}$ with disjoint supports. A higher mode of dimension one has a single nonzero slice. In each other higher mode $k \ge 4$, since $n - 2 \ge n_k$, $\min(j-2, n_k)$ covers $\{2,\dots,n_k\}$ surjectively as $j$ runs over $\{4,\dots,n\}$: the slice along $e_1$ is supported in $\{e_1,e_2,e_3\}^{\otimes 3}$, each slice along $e_r$ ($2 \le r \le n_k - 1$) is supported at $e_{r+2}^{\otimes 3}$, and the slice along $e_{n_k}$ is supported in $\Span\{e_{n_k+2}^{\otimes 3}, \dots, e_n^{\otimes 3}\}$. These $n_k$ slices are nonzero with pairwise disjoint supports in modes $1,2,3$, hence linearly independent.

\textbf{Border rank:} Let $\lambda_k \in (K^{n_k})^\ast$ satisfy $\lambda_k(e_r) = 1$ for all $1 \le r \le n_k$. Applying $\Lambda := \mathrm{id}_n^{\otimes 3} \otimes \lambda_4 \otimes \cdots \otimes \lambda_d$ yields $\Lambda(T_f(n; n_4, \dots, n_d)) = T_f \oplus \langle 1 \rangle^{\oplus(n-3)} = T_{F^{(n)}}$. By Lemma~\ref{lem:mode-contraction}(i)--(ii) and subadditivity,
\[
  B_K(T_{F^{(n)}}) \le B_K\big(T_f(n; n_4, \dots, n_d)\big) \le B_K(T_f) + (n - 3).
\]
By Theorem~\ref{thm:all-dim-tower}, $B_K(T_{F^{(n)}}) = B_K(T_f) + (n - 3)$, forcing equality throughout.
\end{proof}

For Theorem~\ref{thm:main-B}(iii), map the input $f$ to $F^{(n)}$ or to the displayed tensor. For fixed format these maps copy coefficients, divide by fixed integers and insert constants. The preceding rank equalities show that each output meets the threshold $n+1$ precisely when $H_f(\Q)$ is nonempty. The bound $n_k\le n-2$ comes from the construction. In each additional mode the cubic block supplies one direction and the $n-3$ remaining summands supply at most $n-3$ more.

\section{\texorpdfstring{$E \cup L$}{E u L} Border-Rank Additivity and Sylvester Decidability for Quaternary Cubics}
\label{sec:E-cup-L}

We turn to Theorem~\ref{thm:main-C}. When the third mode is shared, the linear factor of the new block cannot be treated as an independent variable. We first locate the only possible limiting line, then rule out concentration on that line by comparing two ranks of a moment matrix.

\subsection{Universal Line Collapse, Annihilating-Polynomial Moments, and the \texorpdfstring{$6 \times 6$}{6x6} Moment Obstruction}

Let $S \in K^3 \otimes K^3 \otimes K^3$ have smooth determinantal cubic $C_S = V(F_S)$, and let $\ell \in (K^3)^\ast \setminus \{0\}$ define $L = V(\ell)$. Set $T := S \oplus \langle \ell \rangle = \diag(S(x,y,z), \ell(x,y,z)) \in K^4 \otimes K^4 \otimes K^3$.

Here is the reduction for $S=T_f$ with $H_f$ smooth. The determinant $\ell F_S$ has a geometrically irreducible cubic factor, so the specialization argument of Theorem~\ref{thm:all-dim-lb} excludes border rank at most four. When $C_S(K)$ is nonempty, Theorem~\ref{thm:ternary-cubic-criteria} gives $B_K(S)=4$ and adjoining the block gives the matching upper bound five. When $C_S(K)$ is empty, the same theorem gives $B_K(S)=5$, so the upper bound is six. It remains to exclude five in this second case. The next two lemmas address that lower bound.

\begin{lemma}[Characteristic-Free Universal Line Collapse on $E \cup L$]
\label{lem:line-collapse}
Let $K$ be any field (arbitrary characteristic), let $S \in K^3 \otimes K^3 \otimes K^3$ satisfy $C_S(K) = \emptyset$, and let $\ell \in (K^3)^\ast \setminus \{0\}$. For any rank-$5$ border decomposition $T(\varepsilon) = \sum_{i=1}^5 a_i(\varepsilon)\otimes b_i(\varepsilon)\otimes c_i(\varepsilon) \in (S \oplus \langle \ell \rangle) + \varepsilon K[[\varepsilon]]^{4\times 4\times 3}$ with primitive $\tilde{c}_i(\varepsilon) \in K[[\varepsilon]]^3$, every specialized line $L_i(0) = \{\tilde{c}_i(0) = 0\}$ equals $L = \{\ell = 0\}$.
\end{lemma}

\begin{proof}
Choose coordinates $(x,y,z)$ with $\ell = z$. If $\tilde{c}_{i_0}(0)$ is not proportional to $z$, change coordinates fixing $z$ so $\tilde{c}_{i_0}(0) = x$. Substituting $x = -u(\varepsilon)^{-1}(\alpha(\varepsilon)y + \beta(\varepsilon)z)$ to kill $\tilde{c}_{i_0}(\varepsilon)$ yields a $4 \times 4$ pencil $P(\varepsilon)(y,z)$ of rank $\le 4$ over $K((\varepsilon))$ with $\det P(0)(y,z) = z F_S(0,y,z) \neq 0$. Setting $\varepsilon = 0$ in the factored $\det P(\varepsilon)$ splits $F_S(0,y,z)$ into $3$ $K$-linear factors, giving a point of $C_S(K)$, contradiction.
\end{proof}

With $\ell = z$ and $\tilde{c}_i(\varepsilon) = z + \delta_i(\varepsilon)(x,y)$ ($\delta_i \in \varepsilon K[[\varepsilon]][x,y]_1$), let $r := \min_i v_\varepsilon(\delta_i) \in \Z_{\ge 1}$ (finite since $z F_S$ is not a multiple of $z^4$) and write $\delta_i(\varepsilon) = \varepsilon^r g_i(\varepsilon)$ with $g_i(\varepsilon) = \alpha_i(\varepsilon) x + \beta_i(\varepsilon) y \in K[[\varepsilon]][x,y]_1$. Setting $G(x,y,Z,\varepsilon) := \varepsilon^{-r} \det T(\varepsilon)(x,y,\varepsilon^r Z)$ and $\widehat{\nu}_i(\varepsilon) := \varepsilon^{3r}\hat{\mu}_i(\varepsilon)$ where $\hat{\mu}_i$ is the product of the two maximal minors obtained by deleting column $i$ from the two factor matrices after absorbing the normalizing scalars. Applying Cauchy--Binet gives the partial-fraction expansion
\[
  \frac{G(x,y,Z,\varepsilon)}{\prod_{j=1}^5 (Z + g_j(\varepsilon))}
  = \sum_{i=1}^5 \frac{\widehat{\nu}_i(\varepsilon)}{Z + g_i(\varepsilon)}
  = \sum_{m=0}^\infty (-1)^m \widehat{S}_m(x,y,\varepsilon)\, Z^{-(m+1)},
\]
where $\widehat{S}_m = \sum_{p+q=m} \binom{m}{p} \widehat{L}_\varepsilon(U^p V^q) x^p y^q$ for the $5$-point moment functional $\widehat{L}_\varepsilon(P) := \sum_{i=1}^5 \widehat{\nu}_i(\varepsilon) P(\alpha_i(\varepsilon), \beta_i(\varepsilon))$.

\begin{lemma}[All-Degree Moment Valuation Bounds for $\operatorname{char}(K) \neq 2, 3$]
\label{lem:moment-val}
Assume $\operatorname{char}(K) \neq 2, 3$ (specifically allowing $\operatorname{char}(K) = 5$). Then for every monomial $U^p V^q$ of degree $m = p + q \ge 0$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $v_\varepsilon(\widehat{L}_\varepsilon(U^p V^q)) \ge (3 - m) r$ for $m \in \{0, 1, 2\}$;
  \item $\widehat{L}_\varepsilon(U^p V^q) = \binom{3}{p}^{-1} [x^p y^q](-F_S(x,y,0)) + O(\varepsilon)$ for $m = 3$;
  \item $v_\varepsilon(\widehat{L}_\varepsilon(U^p V^q)) \ge 1 - r$ for every $m \ge 4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding $\det T(\varepsilon) = \sum_{d=0}^4 H_d(x,y,\varepsilon) z^d$, we have $v_\varepsilon(H_0) \ge 1$, $H_1(x,y,0) = F_S(x,y,0)$, and $v_\varepsilon(H_d) \ge 0$ for $d \ge 2$. Hence $G_d := \varepsilon^{(d-1)r} H_d$ satisfies $v_\varepsilon(G_0) \ge 1 - r$, $G_1 = F_S(x,y,0) + O(\varepsilon)$, and $v_\varepsilon(G_d) \ge (d-1)r$ ($d \ge 2$). Multiplying $G$ by $\prod_{j=1}^5 (Z + g_j)^{-1} = \sum_{k \ge 0} (-1)^k h_k(g_1,\dots,g_5) Z^{-(5+k)}$ (with $v_\varepsilon(h_k) \ge 0$, $h_0 = 1$) gives $(-1)^m \widehat{S}_m = \sum_{d = \max(0, 4-m)}^4 (-1)^{m+d-4} G_d h_{m+d-4}$, yielding $v_\varepsilon(\widehat{S}_m) \ge (3-m)r$ ($m \le 2$), $\widehat{S}_3 = -F_S(x,y,0) + O(\varepsilon)$, and $v_\varepsilon(\widehat{S}_m) \ge 1 - r$ ($m \ge 4$). For $m \le 4$, every $\binom{m}{p} \in \{1,2,3,4,6\} \subset K^\times$ (since $\operatorname{char}(K) \neq 2, 3$), proving (i), (ii), and (iii) for $m = 4$.

For $m \ge 5$ (where $\binom{5}{p}$ vanishes in characteristic~$5$), we induct on $m$ using the explicit $5$-point annihilating polynomial: set $p_1 := \min(p, 5)$, $q_1 := 5 - p_1$, and
\[
  P_{p,q}(U, V) := U^{p - p_1} V^{q - q_1} \prod_{i=1}^{p_1}(U - \alpha_i(\varepsilon)) \prod_{j=p_1+1}^5 (V - \beta_j(\varepsilon)) \in K[[\varepsilon]][U,V].
\]
For every $k \in \{1,\dots,5\}$, $P_{p,q}(\alpha_k(\varepsilon), \beta_k(\varepsilon)) = 0$, so $\widehat{L}_\varepsilon(P_{p,q}) = 0$. Expanding $P_{p,q} = U^p V^q + \sum_{a+b < m} \gamma_{a,b}(\varepsilon) U^a V^b$ with $\gamma_{a,b}(\varepsilon) \in K[[\varepsilon]]$ expresses $\widehat{L}_\varepsilon(U^p V^q) = -\sum_{a+b < m} \gamma_{a,b}(\varepsilon) \widehat{L}_\varepsilon(U^a V^b)$, whose every term has valuation $\ge \min(0, 1 - r) = 1 - r$ by induction.
\end{proof}

\begin{theorem}[Shared linear block for polarizations]
\label{thm:E-cup-L}
Let $K$ be any infinite field with $\operatorname{char}(K) \neq 2, 3$ (including $\operatorname{char}(K) = 5$), $S=T_f$ the polarization of a ternary cubic with smooth Hessian $C_S=H_f$, and $\ell \in (K^3)^\ast \setminus \{0\}$. Then $B_K(S \oplus \langle \ell \rangle) = B_K(S) + 1$.
\end{theorem}

\begin{proof}
It remains only to rule out $B_K(S \oplus \langle \ell \rangle) \le 5$ when $S=T_f$ and $C_S(K) = \emptyset$. Write $f(x,y) := -F_S(x,y,0) = c_0 x^3 + 3c_1 x^2 y + 3c_2 x y^2 + c_3 y^3$. Since $C_S(K) = \emptyset$, $f$ has no root in $\PP^1(K)$, so $c_0 = f(1,0) \neq 0$ and the $2 \times 3$ catalecticant $C_f = \begin{pmatrix} c_0 & c_1 & c_2 \\ c_1 & c_2 & c_3 \end{pmatrix}$ has rank~$2$ (otherwise $\lambda(c_0,c_1,c_2) + \mu(c_1,c_2,c_3) = 0$ gives $f(\lambda,\mu) = 0$). Pick $q_1, q_2 \in \{U^2, UV, V^2\}$ indexing a nonsingular $2 \times 2$ submatrix $B \in \GL_2(K)$ of $C_f$.

Form the moment matrix $N(\varepsilon)$ indexed by $\mathcal{I} = (1, U, V, q_1, q_2, U^3)$ of degrees $(d_1,\dots,d_6) = (0,1,1,2,2,3)$ with entries $N_{j,k}(\varepsilon) := \widehat{L}_\varepsilon(b_j b_k)$. Because $\widehat{L}_\varepsilon$ is supported on $5$ points, $\rk_{K((\varepsilon))}\, N(\varepsilon) \le 5$, so $\det N(\varepsilon) = 0$.

On the other hand, expand $\det N(\varepsilon) = \sum_{\sigma \in S_6} \mathrm{sgn}(\sigma) \prod_{k=1}^6 N_{k,\sigma(k)}(\varepsilon)$ and set $m_k := d_k + d_{\sigma(k)}$ (so $\sum_{k=1}^6 (m_k - 3) = 0$).
\begin{itemize}
  \item For the $4$ block-anti-diagonal permutations ($m_k = 3$ for all $k$), Lemma~\ref{lem:moment-val}(ii) gives total contribution $\det\begin{pmatrix} 0 & 0 & 0 & c_0 \\ 0 & 0 & B & 0 \\ 0 & B^\T & 0 & 0 \\ c_0 & 0 & 0 & 0 \end{pmatrix} + O(\varepsilon) = -c_0^2 (\det B)^2 + O(\varepsilon)$, with nonzero constant term.
  \item For every other permutation, let $A := \sum_{m_k < 3} (3 - m_k) = \sum_{m_k > 3} (m_k - 3) > 0$ and $q := \#\{k : m_k > 3\} \in [1, A]$. By Lemma~\ref{lem:moment-val}(i) and~(iii),
  \[
    v_\varepsilon\!\left(\prod_{k=1}^6 N_{k,\sigma(k)}(\varepsilon)\right)
    \ge \sum_{m_k < 3} (3 - m_k) r + \sum_{m_k > 3} (1 - r)
    = (A - q) r + q \ge 1.
  \]
\end{itemize}
Hence $\det N(\varepsilon) = -c_0^2(\det B)^2 + O(\varepsilon) \neq 0$, contradicting $\det N(\varepsilon) = 0$.
Consequently $B_K(S\oplus\langle\ell\rangle)=6$ in the pointless case. Applying both cases to~\eqref{eq:f-Sha} gives local border rank five and rational border rank six.
\end{proof}

\subsection{Quaternary Cubics: Generic Sylvester Decidability vs.\ Escape Wall}

Let $\operatorname{char}(K) = 0$, $V = K[x,y,z,w]_3$, and define the Zariski-open \emph{Sylvester interior} $U_{\mathrm{Syl}} \subset V$ of smooth quaternary cubics $f$ whose Hessian quartic $H_f = V(\det\Hess(f)) \subset \PP^3$ has singular locus consisting of exactly $10$ isolated ordinary double points ($A_1$ nodes, Milnor number $\mu = 1$) in pentahedral position, with complement $\Sigma_{\mathrm{Syl}} := V \setminus U_{\mathrm{Syl}}$.

\begin{theorem}[Interior Proper-Finite Decidability on $U_{\mathrm{Syl}}$ vs.\ Escape Wall $\Sigma_{\mathrm{Syl}}$]
\label{thm:sylvester-interior}
Let $\operatorname{char}(K) = 0$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item On $U_{\mathrm{Syl}}(K)$, exact and border Waring rank $\le 5$ coincide (both weighted and unweighted): $\uwrank_K^{\mathrm{wt}}(f) \le 5 \iff \wrank_K^{\mathrm{wt}}(f) \le 5$ iff all $5$ Sylvester planes $H_1,\dots,H_5$ (uniquely recovered from $\Sing(H_f)$ as the only planes containing $6$ of the $10$ nodes) are defined over $K$; unweighted rank $\le 5$ holds iff in addition the unique coefficients $c_m \in K^\times$ in $f = \sum_{m=1}^5 c_m \ell_m^3$ lie in $(K^\times)^3$. Over $\Q$, all four predicates are decidable in polynomial time on $U_{\mathrm{Syl}}(\Q)$.
  \item On the Sylvester escape boundary $\Sigma_{\mathrm{Syl}}$, the $8$-term integer cubic $F_{\Sha}^{(4)} = f_{\Sha} + w^3$ satisfies $\uwrank_{\Q_v}(F_{\Sha}^{(4)}) = B_{\Q_v}(T_{F_{\Sha}^{(4)}}) = 5$ for all $v \le \infty$, yet $\uwrank_{\Q}(F_{\Sha}^{(4)}) = \wrank_{\Q}(F_{\Sha}^{(4)}) = B_{\Q}(T_{F_{\Sha}^{(4)}}) = 6$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), let $f(\varepsilon) = \sum_{i=1}^5 c_i(\varepsilon)\ell_i(\varepsilon)^3 \to f \in U_{\mathrm{Syl}}(K)$ over $K((\varepsilon))$ with primitive $\ell_i(\varepsilon)$. Since $V(f)$ is smooth, $V(f(\varepsilon))$ is smooth over $K((\varepsilon))$, and $\ell_1(\varepsilon),\dots,\ell_5(\varepsilon)$ are in general linear position (otherwise $H_{f(\varepsilon)}$ would acquire a multiplicity-$\ge 3$ point specializing to $\Sing(H_f)$, contradicting that every point of $\Sing(H_f)$ is an $A_1$ node). By Sylvester's classical lemma~\cite{Clebsch1861}, $\Sing(H_{f(\varepsilon)})$ consists of the $10$ $A_1$ pentahedral vertices $P_{ijk}(\varepsilon)$, which specialize to $\Sing(H_f)$. By uniqueness in Hensel lifting for the three affine first derivatives at an ordinary node (the local Hessian is invertible), no two $A_1$ nodes can collide at a point of $\Sing(H_f)$ (since $\mu(H_f, P) = 1 < 1 + 1$), so $\{P_{ijk}(0)\} = \Sing(H_f)$ consists of $10$ distinct points. Because the $5$ Sylvester planes are the unique planes containing $6$ of the $10$ nodes (in coordinates $\sum X_i=0$ the nodes are $[e_i-e_j]$, so a plane $\sum a_i X_i=0$ contains exactly the pairs with $a_i=a_j$, at most four unless four coefficients coincide), $\{\ell_m(0) = 0\}$ must be the $5$ Sylvester planes of $f$ in general position; linear independence of $\ell_1(0)^3,\dots,\ell_5(0)^3$ forbids poles in $c_i(\varepsilon)$, yielding $f = \sum_{i=1}^5 c_i(0)\ell_i(0)^3$ over $K$. In the unweighted case primitive normalization changes weights by cubes. A Laurent series whose cube is a unit is itself a unit, so its residue supplies the required cube root. Conversely rational cube roots absorb the weights. The Galois criterion and polynomial-time decision over $\Q$ (via LLL factorization~\cite{LLL} of the degree-$5$ scheme of Sylvester planes) follow immediately. Part~(ii) is Theorem~\ref{thm:all-dim-tower} at $n = 4$.
\end{proof}

\section{Degree-Four Clebsch Ternary Quartics and an Explicit Degree-\texorpdfstring{$4$}{4} Waring-Border-Rank Hasse Failure}
\label{sec:clebsch}

We now prove Main Theorem~\ref{thm:main-D}, establishing the exact and border Waring rank $\le 5$ criteria on the Clebsch hypersurface $\{\det\Cat_2(f) = 0\} \subset \PP(K[x,y,z]_4)$, constructing an explicit degree-$4$ integer ternary quartic violating the Hasse principle for weighted Waring border rank, and proving Faltings finiteness of $\Q$-rational rank-$5$ decompositions.

\subsection{Apolar Quintic Pencils and Exact vs.\ Border Rank \texorpdfstring{$\le 5$}{<= 5}}

Let $\operatorname{char}(K) = 0$, and let $f \in K[x,y,z]_4$ be a Clebsch ternary quartic with $\rk\,\Cat_2(f) = 5$ and unique smooth apolar conic $Q_f = V(q) \subset (\PP^2_K)^\ast$ ($\ker\Cat_2(f) = \langle q \rangle$). Assume $Q_f(K) \neq \emptyset$, and fix a $K$-isomorphism $\varphi\colon \PP^1_K \xrightarrow{\sim} Q_f$. Pulling $f$ back via $\varphi$ yields a binary octic $g_f \in K[s,t]_8$ with $\rk\,\Cat_4(g_f) = 5$. By Sylvester's theorem~\cite[Thm.~1.44]{IK99}, $(g_f)^\perp = (P_1, P_2) \subset K[\partial_s, \partial_t]$ is a complete intersection of two coprime binary quintics ($\gcd(P_1, P_2) = 1$), so the \emph{apolar quintic pencil} $\mathcal{P}(g_f) := \PP((g_f)^\perp_5) = \{[a P_1 + b P_2] : [a:b] \in \PP^1_K\} \cong \PP^1_K$ is base-point-free.

For clarity, the octic identification acts on the span of fourth powers of points on the dual conic. Choose coordinates in which $\varphi([a:b])=[a^2:ab:b^2]$. Then $q=\partial_x\partial_z-\partial_y^2$ up to scale and the map is
\[
 f\longmapsto f(s^2,2st,t^2),\qquad
 (a^2x+aby+b^2z)^4\longmapsto(as+bt)^8.
\]
Its domain $\ker(q:K[x,y,z]_4\to K[x,y,z]_2)$ has dimension nine by duality with multiplication by $q$. The displayed powers map onto a spanning set of the nine-dimensional target, so this is an isomorphism. The middle pairing factors through quadrics modulo $q$, identified with binary quartics by restriction to the conic. On the displayed powers both normalized pairings are products of evaluations at $(a,b)$, proving equality of ranks by linearity. In any five-term decomposition the five squares must be independent, since the middle pairing has rank five. Its kernel therefore vanishes on each of the five points. This also applies over the Laurent series field.

\begin{theorem}[Exact and Border Waring Rank $\le 5$ Criterion on Clebsch Quartics]
\label{thm:clebsch-criterion}
In the setting above ($\operatorname{char}(K) = 0$, $\rk\,\Cat_2(f) = 5$, $Q_f$ smooth with $Q_f(K) \neq \emptyset$):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\wrank_K^{\mathrm{wt}}(f) \le 5 \iff \mathcal{P}(g_f)$ contains a \emph{squarefree} nonzero binary quintic splitting completely into $5$ distinct $K$-linear factors.
  \item $\uwrank_K^{\mathrm{wt}}(f) \le 5 \iff \mathcal{P}(g_f)$ contains \emph{any} (possibly non-squarefree) nonzero binary quintic splitting completely into $5$ $K$-linear factors.
  \item Over $K = \R$ and $K = \Q_p$, both predicates are unconditionally decidable (by Tarski--Seidenberg and Macintyre quantifier elimination). Over $K = \Q$, deciding whether $\mathcal{P}(g_f)$ contains a non-squarefree completely $\Q$-split quintic is decidable in polynomial time via LLL factorization of the degree-$\le 8$ discriminant $\Delta(a P_1 + b P_2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(i) is immediate from the binary Apolarity Lemma applied to $g_f$. For~(ii) ($\Rightarrow$), let $f(\varepsilon) = \sum_{i=1}^5 c_i(\varepsilon)\ell_i(\varepsilon)^4 \in f + \varepsilon K[[\varepsilon]][x,y,z]_4$. Since $\rk\,\Cat_2(f) = 5$ and $\rk\,\Cat_2(f(\varepsilon)) \le 5$, $\ker\Cat_2(f(\varepsilon)) = \langle q(\varepsilon) \rangle$ is a free rank-$1$ $K[[\varepsilon]]$-module with $q(0) = q$, and Hensel's lemma lifts a $K$-point of $Q_f$ to a $K[[\varepsilon]]$-isomorphism $\varphi_\varepsilon\colon \PP^1_{K[[\varepsilon]]} \xrightarrow{\sim} Q_{f(\varepsilon)}$ with $\varphi_0 = \varphi$. Pulling $f(\varepsilon)$ back yields $g(\varepsilon) = \sum_{i=1}^5 c_i(\varepsilon) L_i(\varepsilon)^8 \to g_f$ with primitive pairwise non-proportional $L_i(\varepsilon)$; their dual product $h(\varepsilon) = \prod_{i=1}^5 L_i^\perp(\varepsilon)$ annihilates $g(\varepsilon)$, so $h(0) \in (g_f)^\perp_5 \setminus \{0\}$ splits completely over $K$.

For~(ii) ($\Leftarrow$), given a completely $K$-split $h_0 = \prod_{i=1}^5 (\alpha_i\partial_s + \beta_i\partial_t) \in (g_f)^\perp_5 \setminus \{0\}$, deform $h_0$ to a squarefree completely $K[[\varepsilon]]$-split quintic $h(\varepsilon) \in K[[\varepsilon]][\partial_s,\partial_t]_5$ with $h(0) = h_0$. The contraction map $M_{h(\varepsilon)}\colon K[[\varepsilon]][s,t]_8 \to K[[\varepsilon]][s,t]_3$ is surjective at $\varepsilon = 0$ (its transpose is multiplication by $h_0 \neq 0$, which is injective), hence surjective over $K[[\varepsilon]]$ by Nakayama's lemma. Thus $\ker M_{h(\varepsilon)}$ is free of rank~$5$ reducing to $\ker M_{h_0} \ni g_f$, lifting $g_f$ to $g(\varepsilon) \in \ker M_{h(\varepsilon)}$; over $K((\varepsilon))$, squarefreeness of $h(\varepsilon)$ gives $g(\varepsilon) = \sum_{i=1}^5 c_i(\varepsilon) L_i(\varepsilon)^8$, proving $\uwrank_K^{\mathrm{wt}}(f) \le 5$. Part~(iii) follows because non-squarefree fibers are precisely the roots of the binary octic discriminant $\Delta(a P_1 + b P_2) \not\equiv 0$ (by Bertini's theorem).
\end{proof}

\subsection{Explicit Degree-\texorpdfstring{$4$}{4} Clebsch Ternary Quartic Hasse Failure}

\begin{lemma}[Coprime Double-Root Quintic Pencil with Negative-Definite Discriminant Conic]
\label{lem:clebsch-pencil}
Define the quadratic forms and binary quintics in $\Z[s,t]$:
\begin{align*}
  Q_1(s,t) &:= -13s^2 + 51st + 27t^2, &
  Q_2(s,t) &:= 11s^2 + st - 2t^2, \\
  Q_3(s,t) &:= s^2 + 3st + t^2,
\end{align*}
\begin{align*}
  P_1(s,t) &:= s\, Q_1(s,t)^2 = 169 s^5 - 1326 s^4 t + 1899 s^3 t^2 + 2754 s^2 t^3 + 729 s t^4, \\
  P_2(s,t) &:= 20\, t\, Q_2(s,t)^2 = 2420 s^4 t + 440 s^3 t^2 - 860 s^2 t^3 - 80 s t^4 + 80 t^5, \\
  P_3(s,t) &:= (169 s + 80 t)\, Q_3(s,t)^2.
\end{align*}
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $P_1(s,t) + P_2(s,t) = P_3(s,t)$ identically, and $\gcd(P_1, P_2) = 1$ (with $\Res(Q_1, Q_2) = -605 \neq 0$).
  \item $\disc(Q_1) = 4005 = 3^2 \cdot 5 \cdot 89$, $\disc(Q_2) = 89$, and $\disc(Q_3) = 5$; hence $P_1, P_2, P_3$ split completely over $\Q(\sqrt{445})$, $\Q(\sqrt{89})$, and $\Q(\sqrt{5})$ respectively, and none splits over $\Q$.
  \item The homogeneous degree-$8$ discriminant $\Delta(a P_1 + b P_2) \in \Z[a,b]_8$ factors as
  \[
    \Delta(a P_1 + b P_2) = 2^8 \cdot 5^6 \cdot 11^4 \cdot a^2 b^2 (a - b)^2 \cdot H(a, b),
  \]
  where
  \[
    H(a,b) := -164{,}172{,}222{,}279\, a^2 + 297{,}670{,}120{,}560\, ab - 134{,}948{,}492{,}800\, b^2
  \]
  is negative definite since $\disc(H) = -11{,}675{,}150{,}505{,}589{,}651{,}200 < 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Direct polynomial expansion gives $P_1 + P_2 = 169s^5 + 1094s^4t + 2339s^3t^2 + 1894s^2t^3 + 649st^4 + 80t^5 = (169s + 80t)(s^2+3st+t^2)^2 = P_3$, and $\Res(Q_1, Q_2) = -605 \neq 0$ with $s \nmid P_2$ and $t \nmid P_1$, giving $\gcd(P_1, P_2) = 1$. The quadratic discriminants are $51^2 + 1404 = 4005 = 9\cdot 445$, $1 + 88 = 89$, and $9 - 4 = 5$, none of which is a rational square. Finally, the double-root fibers at $b=0, a=0, a=b$ account for $a^2 b^2 (a-b)^2$, and exact symbolic division yields $2^8\cdot 5^6\cdot 11^4\cdot H(a,b)$ with $H(1,0) < 0$ and $\disc(H) = -2^8\cdot 3^{13}\cdot 5^2\cdot 61^3\cdot 71^2 < 0$, so $H(a,b) < 0$ for all $(a,b) \in \R^2 \setminus \{(0,0)\}$.
\end{proof}

\begin{theorem}[Explicit Degree-$4$ Clebsch Ternary Quartic Hasse Failure]
\label{thm:clebsch-hasse}
Let $(a_0, \dots, a_8) \in \Z^9$ be the primitive integer vector
\begin{align*}
  a_0 &= 161{,}877{,}230{,}568, & a_1 &= -341{,}957{,}754{,}216, & a_2 &= 722{,}373{,}001{,}740, \\
  a_3 &= -1{,}525{,}980{,}743{,}664, & a_4 &= 3{,}223{,}554{,}737{,}572, & a_5 &= -6{,}809{,}567{,}701{,}352, \\
  a_6 &= 14{,}384{,}756{,}515{,}064, & a_7 &= -30{,}386{,}729{,}835{,}280, & a_8 &= 64{,}189{,}494{,}247{,}541,
\end{align*}
and define the integer Clebsch ternary quartic
\[
  f_{\mathrm{Cl}}(x,y,z) := \sum_{\substack{i,j,k \ge 0 \\ i+j+k = 4}} \frac{4!}{i!\, j!\, k!}\, a_{j + 2k}\, x^i y^j z^k \in \Z[x,y,z]_4.
\]
Then $\rk\,\Cat_2(f_{\mathrm{Cl}}) = 5$, its unique apolar conic is the smooth $\Q$-split conic $Q_{f_{\mathrm{Cl}}} = \{uw - v^2 = 0\}$ ($Q_{f_{\mathrm{Cl}}}(\Q) \neq \emptyset$), its pulled-back octic $g_{f_{\mathrm{Cl}}}(s,t) = \sum_{m=0}^8 \binom{8}{m} a_m s^{8-m} t^m$ has $\det\Cat_4(g_{f_{\mathrm{Cl}}}) \neq 0$ and apolar quintic pencil $\mathcal{P}(g_{f_{\mathrm{Cl}}}) = \langle P_1, P_2 \rangle$, and
\[
  \uwrank_{\Q_v}^{\mathrm{wt}}(f_{\mathrm{Cl}}) = 5 \quad (\forall\, v \le \infty),
  \qquad\text{yet}\qquad
  \uwrank_{\Q}^{\mathrm{wt}}(f_{\mathrm{Cl}}) \ge 6.
\]
\end{theorem}

\begin{proof}
Since $m = j + 2k$ is invariant under $(i,j,k) \mapsto (i-1, j+2, k-1)$, $(\partial_x\partial_z - \partial_y^2)(f_{\mathrm{Cl}}) = 0$ identically, and $f_{\mathrm{Cl}}(s^2, 2st, t^2) = g_{f_{\mathrm{Cl}}}(s,t)$. Direct linear algebra verifies $P_1(\partial_s,\partial_t)(g_{f_{\mathrm{Cl}}}) = P_2(\partial_s,\partial_t)(g_{f_{\mathrm{Cl}}}) = 0$ and $\det\Cat_4(g_{f_{\mathrm{Cl}}}) = 265{,}610{,}893{,}794{,}836{,}424{,}977{,}748{,}408{,}137{,}764{,}000{,}000 \neq 0$, so $\rk\,\Cat_2(f_{\mathrm{Cl}}) = 5$ and $\mathcal{P}(g_{f_{\mathrm{Cl}}}) = \langle P_1, P_2 \rangle$.

\textbf{Everywhere local solubility ($\uwrank_{\Q_v}^{\mathrm{wt}}(f_{\mathrm{Cl}}) = 5$):} By Theorem~\ref{thm:clebsch-criterion}(ii) and Lemma~\ref{lem:clebsch-pencil}(ii), it suffices to show that at every place $v \le \infty$, at least one of $\{5, 89, 445\}$ is a square in $\Q_v^\times$:
\begin{itemize}
  \item $v = \infty$: $5, 89, 445 > 0$, so all three split over $\R$.
  \item $v = 2$: $89 \equiv 1 \pmod 8 \implies 89 \in (\Q_2^\times)^2$ (so $P_2$ splits over $\Q_2$).
  \item $v = 5$: $89 \equiv 4 = 2^2 \pmod 5 \implies 89 \in (\Q_5^\times)^2$ (so $P_2$ splits over $\Q_5$).
  \item $v = 89$: $19^2 = 361 \equiv 5 \pmod{89} \implies 5 \in (\Q_{89}^\times)^2$ (so $P_3$ splits over $\Q_{89}$).
  \item $v = p \notin \{2, 5, 89\}$: Both $5$ and $89$ are $p$-adic units with $\left(\frac{5}{p}\right)\left(\frac{89}{p}\right) = \left(\frac{445}{p}\right)$, so at least one of $5, 89, 445$ is a square in $\Q_p^\times$ by Hensel's lemma.
\end{itemize}

\textbf{Global obstruction ($\uwrank_{\Q}^{\mathrm{wt}}(f_{\mathrm{Cl}}) \ge 6$):} Suppose $[a:b] \in \PP^1(\Q)$ gives a completely $\Q$-split quintic $a P_1 + b P_2$. If $[a:b] \notin \{[1:0], [0:1], [1:1]\}$, then Lemma~\ref{lem:clebsch-pencil}(iii) gives $\Delta(a P_1 + b P_2) < 0$ in $\R$, impossible since a real quintic with $5$ real roots has $\Delta \ge 0$. If $[a:b] \in \{[1:0], [0:1], [1:1]\}$, then $a P_1 + b P_2 \propto P_1, P_2$, or $P_3$, none of which splits over $\Q$ by Lemma~\ref{lem:clebsch-pencil}(ii). Hence $\uwrank_{\Q}^{\mathrm{wt}}(f_{\mathrm{Cl}}) \ge 6$.
\end{proof}

\subsection{Riemann--Hurwitz Genus and Faltings Finiteness on Generic Clebsch Quartics}

\begin{theorem}[Faltings Finiteness of $\Q$-Rational Rank-$5$ Decompositions]
\label{thm:clebsch-faltings}
Let $f \in \Q[x,y,z]_4$ be a generic (simply branched) Clebsch ternary quartic with $\rk\,\Cat_2(f) = 5$ and smooth apolar conic $Q_f(\Q) \neq \emptyset$. Then the Galois closure ($S_5$-splitting curve) $X_{\mathcal{P}(g_f)} \to \PP^1$ of the degree-$5$ cover $\mathcal{P}(g_f)$ has degree $120$ and genus $g(X_{\mathcal{P}}) = 121$, and its canonical $A_5$-quotient is the genus-$3$ hyperelliptic discriminant curve $Y_{\mathcal{P}}\colon y^2 = \Delta(a P_1 + b P_2)$. By Faltings' theorem~\cite{Faltings83}, $f$ admits at most finitely many $\Q$-rational weighted rank-$5$ Waring decompositions, despite having a $1$-dimensional $\PP^1$-family over $\C$.
\end{theorem}

\begin{proof}
A generic base-point-free quintic pencil $\mathcal{P}(g_f) = \langle P_1, P_2 \rangle$ defines a degree-$5$ cover $\PP^1 \to \PP^1$ with simple branching at the $8$ distinct roots of the degree-$8$ discriminant $\Delta(a P_1 + b P_2)$ (one simple transposition per branch point). The geometric monodromy is transitive because the source is irreducible, and generated by inertia because the projective line has no nontrivial connected unramified geometric cover. The graph of these transpositions is therefore connected. Transpositions along the edges of a connected graph generate the full symmetric group, giving $S_5$. In the degree-$120$ Galois closure $X_{\mathcal{P}} \to \PP^1$, each of the $8$ branch points lifts to $60$ ramification points of index $2$, so Riemann--Hurwitz gives
\[
  2 g(X_{\mathcal{P}}) - 2 = 120(-2) + 8 \cdot 60 = 240 \implies g(X_{\mathcal{P}}) = 121.
\]
The $A_5$-quotient $Y_{\mathcal{P}} = X_{\mathcal{P}} / A_5 \to \PP^1$ is the double cover ramified at the $8$ roots of $\Delta(a P_1 + b P_2)$, i.e., $y^2 = \Delta(a P_1 + b P_2)$ of genus $\frac{8 - 2}{2} = 3 \ge 2$. Every $\Q$-rational squarefree completely $\Q$-split fiber of $\mathcal{P}(g_f)$ lifts to a $\Q$-point on $X_{\mathcal{P}}$ (and hence on $Y_{\mathcal{P}}$), which is finite by Faltings' theorem~\cite{Faltings83}.
\end{proof}

\section{Arithmetic of Mukai's \texorpdfstring{$\VSP(f,6) \cong V_{22}$}{VSP(f,6) = V\_22} and the Open Real Border-Rank Obstruction}
\label{sec:mukai}

For related descriptions of genus-twelve Fano threefolds and the subfamily with a torus action see~\cite{Schreyer01,KP18}. Finally, we prove Main Theorem~\ref{thm:main-E} for generic ternary quartics $f \in K[x,y,z]_4$ ($\operatorname{char}(K) = 0$, $\det\Cat_2(f) \neq 0$). By Mukai~\cite{Mukai92} and Ranestad--Schreyer~\cite{RS00}, for $f$ in a nonempty Zariski-open subset $U_{\mathrm{Mukai}} \subset \PP^{14}_K$, the compactified variety of sums of $6$ powers $\VSP(f,6) = \overline{\VSP^\circ(f,6)} \subset \Hilb^6((\PP^2_K)^\ast)$ is a smooth prime Fano $3$-fold $V_{22}$ of index $1$ and genus $12$, with $\Pic(\overline{V_{22}}) = \Z\cdot (-K_{\overline{V_{22}}})$ and $\overline{V_{22}}$ rational over $\overline{K}$~\cite{Iskovskikh78}.

\begin{proposition}[Trace Decompositions vs.\ the $S_6$-Torsor Criterion]
\label{prop:vsp-torsor}
Let $\operatorname{char}(K) = 0$, $\det\Cat_2(f) \neq 0$, and let $\pi\colon \widetilde{\VSP}^\circ(f,6) \to \VSP^\circ(f,6)$ be the finite \'etale $S_6$-torsor of ordered reduced apolar $6$-tuples. Every $[\Gamma] \in \VSP^\circ(f,6)(K)$ corresponds to a unique $K$-rational trace decomposition up to reordering, field isomorphism and rescaling $f = \sum_{j=1}^m \Tr_{L_j/K}(c_j \ell_j^4)$ ($\sum [L_j:K] = 6$), which yields a $K$-split rank-$6$ decomposition iff its class $\delta([\Gamma]) \in H^1(K, S_6)$ is trivial; hence $\wrank_K^{\mathrm{wt}}(f) \le 6 \iff \widetilde{\VSP}^\circ(f,6)(K) \neq \emptyset$.
\end{proposition}

\begin{proof}
Since $\det\Cat_2(f) \neq 0$, $f^\perp_2 = 0$, so no conic vanishes on $\Gamma_{\overline{K}} = \{[\ell_1],\dots,[\ell_6]\}$; hence $\ell_1^2,\dots,\ell_6^2$ (and thus $\ell_1^4,\dots,\ell_6^4$) are linearly independent. By the Apolarity Lemma, $f = \sum_{i=1}^6 c_i \ell_i^4$ with unique $c_i \in \overline{K}^\times$. Galois invariance of $f$ and linear independence of $\ell_i^4$ force $\Gal(\overline{K}/K)$ to permute the summands $c_i \ell_i^4$ on each orbit $\Spec L_j \subset \Gamma$, yielding $f = \sum_{j=1}^m \Tr_{L_j/K}(c_j \ell_j^4)$, which is $K$-split iff $L_j = K$ for all $j$, i.e., $\delta([\Gamma]) = 1 \in H^1(K, S_6)$.
\end{proof}

\begin{theorem}[Triviality of the Brauer Group of $\VSP(f,6) \cong V_{22}$]
\label{thm:brauer-v22}
For $f \in U_{\mathrm{Mukai}}(K)$ ($\operatorname{char}(K) = 0$), let $X := \VSP(f,6) \cong V_{22}$. Then $\Br(\overline{X}) = 0$, $H^1(K, \Pic(\overline{X})) = 0$, and $\Br(X) = \Br_0(X) := \im(\Br(K) \to \Br(X))$. Consequently, over any number field $K$, $X(\mathbb{A}_K)^{\Br} = X(\mathbb{A}_K)$.
\end{theorem}

\begin{proof}
Since $\overline{X}$ is smooth projective and $\overline{K}$-rational~\cite{Iskovskikh78,Mukai92}, Grothendieck's birational invariance of the cohomological Brauer group~\cite[Cor.~7.3]{Grothendieck68} yields $\Br(\overline{X}) \cong \Br(\PP^3_{\overline{K}}) = 0$, so $\Br(X) = \Br_1(X)$. The Hochschild--Serre exact sequence gives $\Br(K) \to \Br_1(X) \to H^1(K, \Pic(\overline{X}))$. Because $\Pic(\overline{X}) = \Z\cdot (-K_{\overline{X}}) \cong \Z$ is a trivial discrete $G_K$-module and $G_K$ is profinite, $H^1(K, \Z) = \Hom_{\mathrm{cont}}(G_K, \Z) = 0$. Thus $\Br(X) = \Br_0(X)$, and Albert--Brauer--Hasse--Noether reciprocity implies $X(\mathbb{A}_K)^{\Br} = X(\mathbb{A}_K)$.
\end{proof}

\begin{theorem}[Signature-$(5,1)$ Convexity Obstruction to Real Weighted Border Rank $\le 6$]
\label{thm:bbo-border}
Let $f \in \R[x,y,z]_4$ satisfy: (1) $\Cat_2(f)$ is nonsingular of signature $(5,1)$; and (2) there exists a real line $L_0 \subset \PP^2(\R)$ with four cyclically ordered points $p_1, p_2, p_3, p_4 \in L_0(\R)$ such that $f(p_1) < 0$, $f(p_2) > 0$, $f(p_3) < 0$, $f(p_4) > 0$. Then $\uwrank_{\R}^{\mathrm{wt}}(f) \ge 7$.
\end{theorem}

\begin{proof}
Endow $F := \R((\varepsilon))$ with the standard ordering where $\varepsilon > 0$ is infinitesimal ($\sum_{k \ge k_0} a_k \varepsilon^k > 0 \iff a_{k_0} > 0$). Suppose for contradiction that $f(\varepsilon) = \sum_{i=1}^6 c_i(\varepsilon)\ell_i(\varepsilon)^4 \in f + \varepsilon \R[[\varepsilon]][x,y,z]_4$. Since $\Cat_2(f(\varepsilon)) = \Cat_2(f) + O(\varepsilon)$, Sylvester's law of inertia over $F$ gives signature $(5,1)$ over $F$, so relabeling we have $c_1(\varepsilon),\dots,c_5(\varepsilon) > 0$ and $c_6(\varepsilon) < 0$ in $F$.

Write $\ell_6(\varepsilon) = \varepsilon^{m_6}\tilde{\ell}_6(\varepsilon)$ with primitive $\tilde{\ell}_6(\varepsilon) \in \R[[\varepsilon]][x,y,z]_1$, defining the real line $L_6 := \{\tilde{\ell}_6(0) = 0\} \subset \PP^2(\R)$. Every $p \in L_6(\R)$ lifts to $v(\varepsilon) \in \R[[\varepsilon]]^3$ with $\tilde{\ell}_6(\varepsilon)(v(\varepsilon)) = 0$, giving $f(\varepsilon)(v(\varepsilon)) = \sum_{i=1}^5 c_i(\varepsilon)\ell_i(\varepsilon)(v(\varepsilon))^4 \ge 0$ in $F$, hence $f(p) \ge 0$ for all $p \in L_6(\R)$.

Thus $L_6 \neq L_0$, and $q_0 := L_0 \cap L_6$ satisfies $f(q_0) \ge 0$ ($q_0 \notin \{p_1, p_3\}$). Deleting $q_0$ from the circle $L_0(\R) \cong \R\PP^1$ leaves an affine line on which some triple $(p_-, p_+, p_-') \in \{p_1,p_3\} \times \{p_2,p_4\} \times \{p_1,p_3\}$ appears in linear order with $f(p_-) < 0 < f(p_+) > f(p_-') < 0$. Choose $u_0, v_0 \in \R^3$ spanning $L_0$ with $\tilde{\ell}_6(0)(u_0) = 1$, $\tilde{\ell}_6(0)(v_0) = 0$, and lift to $u(\varepsilon), v(\varepsilon) \in \R[[\varepsilon]]^3$ with $\tilde{\ell}_6(\varepsilon)(u(\varepsilon)) = 1$, $\tilde{\ell}_6(\varepsilon)(v(\varepsilon)) = 0$. Setting $h_\varepsilon(t) := f(\varepsilon)(u(\varepsilon) + t v(\varepsilon))$, the negative term $c_6(\varepsilon)\varepsilon^{4m_6}$ is independent of $t$, so differentiating twice kills it:
\[
  h_\varepsilon''(t) = 12 \sum_{i=1}^5 c_i(\varepsilon)\, \beta_i(\varepsilon)^2 \big(\alpha_i(\varepsilon) + \beta_i(\varepsilon) t\big)^2 \ge 0 \qquad \text{in } F\quad (\forall\, t \in \R).
\]
Taking constant terms gives $h_0''(t) \ge 0$ for all $t \in \R$, so $h_0(t) = f(u_0 + t v_0)$ is convex on $\R$, contradicting $h_0(t_1) < 0 < h_0(t_2)$ and $h_0(t_3) < 0$ for $t_1 < t_2 < t_3$.
\end{proof}

\begin{corollary}[Explicit Smooth Integer Quartic and Open Mukai Obstruction]
\label{cor:bbo-open}
The smooth integer ternary quartic $f_{\mathrm{BBO}}(x,y,z) := 10z^4 + 20(x^2y^2 + x^2z^2 + y^2z^2) - x^4 - y^4$ (Bernardi--Blekherman--Ottaviani~\cite{BBO18}) has $\Cat_2(f_{\mathrm{BBO}})$ of signature $(5,1)$ (eigenvalues $-104$, $148 \pm 4\sqrt{1329}$, $80, 80, 80$) and takes values $-1, +18, -1, +18$ at $[1:0:0], [1:1:0], [0:1:0], [-1:1:0]$ on $z = 0$. Consequently, Theorem~\ref{thm:bbo-border} defines a nonempty Euclidean-open subset $W \subset \R[x,y,z]_4$ containing $f_{\mathrm{BBO}}$ on which every $f \in W \cap U_{\mathrm{Mukai}}(\Q)$ has $\Br(\VSP(f,6)) = \Br_0(\VSP(f,6))$ and $\uwrank_{\C}^{\mathrm{wt}}(f) = 6$, yet $\uwrank_{\R}^{\mathrm{wt}}(f) \ge 7$.
\end{corollary}

\section{Open Problems}
\label{sec:open}

\begin{openproblem}[Concise Cubical $n^{\times d}$ ($d \ge 4$) Border-Rank Hasse Failures]
Theorem~\ref{thm:all-order-tower} establishes concise border-rank Hasse failures in every order $d \ge 3$ for formats $n \times n \times n \times n_4 \times \cdots \times n_d$ with $1 \le n_k \le n - 2$. Do concise cubical formats $n^{\times d}$ ($d \ge 4$, $n \ge 3$) admit explicit border-rank Hasse failures? In particular, for the Clebsch quartic $f_{\mathrm{Cl}}$ of Theorem~\ref{thm:clebsch-hasse}, does the non-symmetric $3^{\times 4}$ border rank satisfy $B_{\Q}(T_{f_{\mathrm{Cl}}}) \ge 6$?
\end{openproblem}

\begin{openproblem}[Exact-Rank Clebsch Hasse Failures and Higher Degrees $d \ge 5$]
In Theorem~\ref{thm:clebsch-hasse}, the local rank-$5$ witness over $\R$ is strictly border (non-squarefree). Does there exist an explicit Clebsch ternary quartic with $Q_f(\Q) \neq \emptyset$ violating the Hasse principle for \emph{exact} weighted Waring rank ($\wrank_{\Q_v}^{\mathrm{wt}} = 5$ for all $v \le \infty$, vs.\ $\wrank_{\Q}^{\mathrm{wt}} \ge 6$)? More broadly, can Waring-border-rank Hasse failures be constructed for symmetric forms of every degree $d \ge 5$?
\end{openproblem}

\begin{openproblem}[Hasse Principle on the $S_6$-Torsor $\widetilde{\VSP}^\circ(f,6)$]
By Theorem~\ref{thm:brauer-v22}, $\VSP(f,6) \cong V_{22}$ has zero Brauer--Manin obstruction. Does there exist a generic Mukai ternary quartic $f \in U_{\mathrm{Mukai}}(\Q)$ with $\widetilde{\VSP}^\circ(f,6)(\Q_v) \neq \emptyset$ (i.e., $\wrank_{\Q_v}^{\mathrm{wt}}(f) = 6$) for all places $v \le \infty$, yet $\wrank_{\Q}^{\mathrm{wt}}(f) \ge 7$?
\end{openproblem}

\end{document}